\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Three-term asymptotics and sharp transport stability for hidden perfect matchings under information constraints},pdfauthor={Luca Pezzullo},pdfkeywords={perfect matchings, asymptotic enumeration, mutual information, optimal transport, stability, transversals}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\fi
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\LL}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ph}{\Phi_c}
\newcommand{\mix}[1]{\overline P_{#1}}
\newcommand{\pr}[1]{\left\langle #1\right\rangle}
\newcommand{\norm}[1]{\left\| #1\right\|_2}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\proj}{\operatorname{proj}}
\newcommand{\bpar}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:#1}}}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\mathrm d}
\newcommand{\W}{\mathsf W}
\newcommand{\cost}{c_*}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\ex}{\mathcal E}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Three-term asymptotics and sharp\\[3pt]
transport stability for hidden perfect matchings\\[3pt]
under information constraints\par}
\vspace{10pt}
{\large Luca Pezzullo}\\[3pt]
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
January 4, 2027
\end{center}
\smallskip
\noindent\emph{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT and Codex,
including the models Sol 5.6, Sol 6.2, Astra 6.2 and Astra 6.3.
The AI tools contributed to the constructions, discovery and internal
checking of proofs, literature searches, and drafting, translation and revision
of the manuscript. They also designed, implemented and ran finite computational
checks. The proofs are independent of these computations.

\medskip
\noindent\textbf{Abstract.}
How many perfect matchings can a family contain if correlated labels
at the endpoints reveal little information about a uniform member?
For a fixed finite pair law with a forbidden pair of positive product
mass, write \(x\) for the information budget in units of single-edge
mutual information \(J\). Under a mean constraint or a common relative
entropy radius, the maximum log cardinality over all sizes is
\[
 x\log_2(cx/e)+\frac{d}{2J}(\log_2 x)^2+O(\log x),
\]
where \(c=1\) for bipartite matchings and \(c=2\) otherwise, and the
support graph determines \(d\). We also treat words of fixed composition.
For lists containing every transversal of each admitted matching, the
squared-logarithm coefficient is \(1/2\).
Near equality, after discarding a small fraction, the family splits into
classes close in Wasserstein distance to uniform completions of prescribed
edges. We obtain sharp constants on the square-root and cube-root deficit
scales and the trade-off between discarded mass and transport cost.
We further prove a sharp chi-squared comparison for spread matching laws
observed through edge colours of prescribed multiplicities.



\section{How many matchings can one list admit?}\label{intro}
A transversal of a perfect matching chooses one endpoint from every edge.
Each matching on \(2t\) points therefore contributes \(2^t\) transversals.
A list with space for \(2^{t+b}\) sets can accommodate many matchings if
their transversals overlap sufficiently. One way to arrange this is to
fix some edges and allow an arbitrary perfect matching on the remaining
points. How much can a more general family gain?

All logarithms are to base two unless written \(\ln\).
For \(b\ge0\), let \(N_{\rm tr}(b)\) be the supremum, over positive integers
\(t\) and lists \(\LL\subseteq\binom{[2t]}{t}\) of size at most \(2^{t+b}\),
of the number of perfect matchings whose transversals all belong to \(\LL\).
\begin{thm}\label{tr}
The supremum is a finite maximum. As \(b\to\infty\),
\[
 \log N_{\rm tr}(b)=b\log(2b/e)+\tfrac12(\log b)^2+\Theta(\log b).
\]
\end{thm}
Here \(\Theta(\log b)\) is positive and bounded above and below by
positive multiples of \(\log b\) for large \(b\).
The coefficient \(1/2\) comes from the size of the middle layer of a Boolean
cube. For all matchings on \(2n\) points, the cost in excess of \(n\) bits is
\(\log\binom{2n}n-n=n-\frac12\log n+O(1)\). Saving half a logarithm
in the budget buys about half a squared logarithm in the count. The upper
bound must recover this saving even when \(t\) is arbitrarily large.

\subsection{Information constraints}
Write \(F_c(t)\) for the number of perfect matchings with \(t\) edges.
In the bipartite case the two parts are fixed and \(F_1(t)=t!\).
On the complete graph \(F_2(t)=(2t)!/(2^t t!)\). We put \(F_c(0)=1\) and
\[
 D_t=F_c(t)/F_c(t-1)=c(t-1)+1,\qquad
 \ph(x)=x\log(cx/e),\qquad \ph(0)=0.
\]
Let \(M\) be uniform on a nonempty family \(\F\) of such matchings.
An observer sees a colour at each vertex. Write \(Y\) for the resulting
word and \(P_m\) for its law given \(M=m\). We consider two experiments.
\begin{enumerate}
\item In the \emph{independent-pair model}, each edge independently receives
a pair of colours with law \(W\) and marginals \(\mu,\nu\). The order is
left to right for \(c=1\). For \(c=2\) the law must be symmetric.
\item In the \emph{histogram model}, \(c=1\). Independently of \(M\), choose
a uniform left word with counts \(t\pi_i\) and copy its colours to the
right along \(M\). Only integral counts are allowed. Here \(W\) denotes
the diagonal pair law with entries \(\pi_i\).
\end{enumerate}
Delete letters of zero marginal mass. For a fixed integer \(q\ge2\), each
alphabet has size at most \(q\). With \(D\) denoting relative entropy in bits,
our notation and support assumption are
\[
 \beta=(\mu\otimes\nu)\{W=0\}\ge\beta_0>0,\quad
 J=D(W\Vert\mu\otimes\nu),\quad J_0=-\log(1-\beta_0)\le J\le\log q .
\]
The lower bound on \(J\) follows by mapping a pair to its support indicator.
The mean constraint is \(g_\F:=I(M;Y)\le JX\). The radius constraint asks
for a common probability law \(Q\) with \(D(P_m\Vert Q)\le JX\) for every
\(m\in\F\). A radius bound implies the mean bound on every subfamily by
\begin{equation}\label{center}
 \E D(P_M\Vert Q)=I(M;Y)+D(\mix{\F}\Vert Q),\qquad
 \mix{\F}=\E P_M.
\end{equation}

\begin{thm}\label{main}
In either experiment and under either constraint, as \(X\to\infty\),
uniformly in the ambient size and the admissible laws,
\[
 \log|\F|\le \ph(X)+O_{q,\beta_0}\big((\log X)^2\big).
\]
For a fixed law let \(L(X)\) be the supremum of \(\log|\F|\) over all
admissible sizes and families for the chosen constraint. Then
\begin{equation}\label{sharp}
 L(X)=\ph(X)+\frac{d}{2J}(\log X)^2+O_{\rm law}(\log X).
\end{equation}
Here \(d\) is determined as follows.
\begin{enumerate}
\item For independent pairs with \(c=1\), it is the number of connected
components of the bipartite support graph of \(W\), less one.
\item For \(c=2\), it is the number of bipartite components of the undirected
support graph. A loop makes its component nonbipartite.
\item For a fixed rational histogram with \(k\) positive frequencies it is \(k-1\).
\end{enumerate}
\end{thm}
For example, the symmetric law equally supported on \((0,1),(1,0)\)
has \(d=1\). The diagonal law equally supported on \((0,0),(1,1)\)
has \(d=0\) on the complete graph and \(d=1\) in the bipartite model.
Thus even at \(J=1\) the coefficient need not be the same.
The error in \eqref{sharp} may depend on the law. In particular we do
not apply the formula uniformly as a positive atom tends to zero.

\bpar{Why forbidden pairs matter.}
In the independent bipartite model fix a strictly positive \(W\) with \(J>0\).
Starting from a reference matching, exchange the partner of the first vertex
with that of any one of the \(t-1\) others. Each resulting observation law has
divergence \(2[J+D(\mu\otimes\nu\Vert W)]\) from the reference law. Indeed the
two new edge factors see \(W\) and the two old ones see the product marginals.
This gives unbounded counts at fixed radius when the support assumption is
removed.

\subsection{Transport stability}
We next ask what a large family looks like. A useful comparison law
fixes some edges and completes the matching uniformly. Since a family
can split into several components, we allow a partition into classes.
In this result \(N=|\F|\) and \(x\) is the given normalised radius
budget in the radius case, but the \emph{actual} normalised information
\(g_\F/J\) in the mean case. We take \(x\to\infty\) and \(\ell=\log x\).

A class \(\B\) with \(n\) free edges specifies \(t-n\) disjoint edges present in
every member. Additional common edges need not be specified. Write \(P^\mathrm{mat}_\B\)
for its uniform matching law and \(U_\B\) for the uniform law on all completions
of the specified edges in the given geometry. Use
\[
 \dd(m,m')=|m\setminus m'|,\qquad
 \W_p(P,Q)=\min_{(X,X')}\big(\E\dd(X,X')^p\big)^{1/p},\qquad
 v_\B=\W_p(P^\mathrm{mat}_\B,U_\B)/x,
\]
where the minimum is over couplings. Fix \(1\le p<\infty\).
Put \(\Delta=(\ph(x)-\log N)_+\). To specify the error scale let
\begin{equation}\label{eq:rho}
 0<\omega\le 1/\ell,\qquad \log(1/\omega)=o(\ell),\qquad \varrho=\Delta/x+\omega .
\end{equation}
For instance one may use \(1/\ell\), \(2^{-\sqrt\ell}\) or
\(2^{-\ell/\log\ell}\). The estimates hold along any sequence satisfying
these conditions. In particular \(\omega=x^{-o(1)}\).

\begin{thm}[Sharp stability]\label{th:stab}
In either experiment suppose \(\varrho=o(1)\). After discarding a fraction \(\alpha\), the remaining
matchings admit a partition into at most \(2^{O(x/\ell)}\) classes, each of size
at least \(N2^{-O(x/\ell)}\), with
\begin{equation}\label{eq:window}
 x-o(x/\ell)\le n\le x+O(x/\ell).
\end{equation}
Set \(c_*=\sqrt{(\ln 2)/2}\).
\begin{enumerate}
\item Under a radius constraint one can take
\(|n-x|=o(x/\ell)\), \(\alpha\le 2^{-x\omega}\) and \(\max_\B v_\B\le(c_*+o(1))\sqrt\varrho\).
\item Under a mean constraint one can take \(\alpha=O(\varrho)\) and
\begin{equation}\label{eq:rms}
 \sum_\B\frac{|\B|}{N}v_\B^2\le c_*^2\,\Delta/x+o(\varrho).
\end{equation}
\item Under a mean constraint, for each fixed \(A>0\) one can instead require
\begin{equation}\label{eq:trade}
 \max_\B v_\B\le A\varrho^{1/3},\qquad
 \alpha\le(c_*^2/A^2+o(1))\varrho^{1/3}.
\end{equation}
In particular the common bound on both errors is
\((c_*^{2/3}+o(1))\varrho^{1/3}\).
\end{enumerate}
The transport constants in parts 1--3 are optimal uniformly, even if the number of classes is
unrestricted and the window is relaxed to \(n=x+O(x/\ell)\). This holds for
each fixed admissible independent-pair law and along any prescribed sequence
of admissible histograms with \(t\to\infty\). For the transversal list problem
the first constant is sharp even for the full family admitted by a list.
\end{thm}

All maximum distances refer to the retained classes. The bound is
uniform over the stated choices of channel, with \(q,\beta_0,p\) fixed.
The lower bounds use sequences with \(\ell\Delta/x\to\infty\). They make no claim of optimality at each individual
deficit. The quadratic average in \eqref{eq:rms} stays quadratic when \(p\)
changes.

\subsection{Related results and structure of the proof}
For a perfect matching on the full ground set, admission by a list is the
shattering condition of Frankl and Pach \cite[Definition~1]{FP}.
They study the size of a matching one can guarantee, a question also
addressed by Claude and Davis \cite{CD}. Here we count full matchings
admitted simultaneously. Permutations acting on subsets arise from
the histogram experiment. Entropy factorisation for weighted block
shuffles on permutations \cite[Theorem~4]{CS} concerns the information
lost by a different randomisation.

The key difficulty in both counting and stability is that the ambient
size need bear no relation to the budget. We first select a subfamily
in which prescribed sets of edges have small inclusion probabilities,
a property related to spread approximations \cite{KZ,Kup}.
We then control likelihood ratios through alternating cycles, as in
database alignment \cite{CMK}, dependency testing \cite[Lemma~1]{PH}
and the broken sample problem \cite[eq.~(22)]{JWX}. Two different
precision requirements lead to two uses of this selection.

\bpar{Counting.}
Maximising the excess over \(\ph\) across all smaller budgets makes the
unknown excess cancel when passing to a fibre. Sections~\ref{sel}
and~\ref{cyc} use this cancellation and successively larger partial
matchings to leave a family whose log size differs from that of the
full completion space by only a polylogarithmic amount. Sampling edges
and resolving orthogonal levels in Sections~\ref{samp} and~\ref{colour}
then show that its observed law is close to the uniform mixture.
The coefficient of the squared logarithm comes from the entropy of
colour counts in Section~\ref{count}.

\bpar{Transport.}
Theorem~\ref{main} now bounds the entropy of every residual fibre.
Sections~\ref{sec:count} and~\ref{sec:localise} use this bound to
localise a family with a prescribed deficit. Grouping cycles by length
and applying the same inclusion bound to each successively revealed
prefix avoids a loss proportional to the number of groups.
The resulting class is large enough to retain the sharp transport
constant. For transport inequalities on permutation groups see
Samson \cite{Samson}. Here the available deficit is defined through
the observations. Sections~\ref{sec:matrix} and~\ref{sec:trans}
convert it into a bound on conditional increments and then a coupling.
Two-block examples in Section~\ref{sec:sharp} give matching lower bounds.

\bpar{A finer observation bound.}
The comparison used for counting has its own sharp form. Sections~\ref{mom}--\ref{ext}
isolate the first level, determine the first correction in a chi-squared
bound and describe the edge marginals near equality. This conclusion
about marginals is separate from the transport statement for families.
Section~\ref{endresult} combines the counting and transport theorems
to control unused information for families near the maximum at a given
budget. Appendix~\ref{app} obtains the best sampling constants from known
spectral identities.

\section{Selecting a family with small inclusion probabilities}\label{sel}
Fix \(t\), the experiment, the law and \(X\). We start with the radius
constraint. Maximise \(\log|\F|-\ph(z)\) over \(0\le z\le X\) and families
of radius at most \(Jz\). The maximum \(B\) exists by finiteness of the
family space, compactness of the simplex of centres and lower semicontinuity
of divergence. A singleton at zero gives \(B\ge0\). Write \(x,\F\) for
a maximising pair and \(N=|\F|\). We need not have \(x=X\).

\subsection{Testing a partial matching}
A proposed edge raises an alarm if its colours lie outside the support
of \(W\). A false edge raises an alarm with probability \(\beta\) for
independent pairs and \(t\beta/(t-1)\) for a prescribed histogram.
For a partial matching with \(s\) false edges relative to a fixed \(m\),
\begin{equation}\label{alarm}
 \PP(\text{no alarm}\mid M=m)\le 2^{-\kappa s},
 \qquad \kappa=\beta_0^2/16 .
\end{equation}
Indeed, join two false edges when they meet the same true edge. This
conflict graph has maximum degree two, so we may keep at least
\(\lceil s/3\rceil\) comparisons involving disjoint true edges. This
suffices for independent pairs. With a histogram, use
\(\lceil\beta_0s/8\rceil\) of these comparisons, each on two fresh
left positions. After \(j<\beta_0 t/8\) comparisons at most \(4jt\) of the
\(\beta t^2\) ordered pairs of distinct colours have been removed.
The conditional alarm probability is at least \(\beta_0/2\) at each step,
even given the exposed letters. This proves \eqref{alarm}.

Let \(l\) be sufficiently large, \(a=\kappa/(48\log q)\) and
\(\tau=2^{-al}\). While some nonempty partial matching of \(k\) available
edges has conditional inclusion probability \(p\ge\tau^k\), choose one
of minimum size, breaking ties deterministically. Query its joint
inclusion bit \(B'\). On a yes answer remove the \(k\) true edges and
their endpoints. A no answer rules out only the conjunction. Each query removes
vertices or shrinks the family, without reading the observations.

At each node, under the conditional law,
\begin{equation}\label{bit}
 H(B')\le\frac{l}{3J} I(B';Y).
\end{equation}
For \(k=1,\ p\le1/2\), projecting onto the absence of an alarm yields
\(I(B';Y)\ge-p\log(1-\beta_0/2)\ge p\beta_0/2\).
For \(p\ge1/2\) independently thin the alarm to have probability
\(\beta_0\) on a false edge. This gives information
\(h(\beta_0(1-p))-(1-p)h(\beta_0)\), with \(h\) binary entropy.
Its ratio to \(h(p)\) is positive and continuous on \([1/2,1)\)
with limit \(\beta_0\). Deterministic bits satisfy \eqref{bit} directly.

For \(k\ge2\), the probability of no alarm before the query is at most
\[
 2^k\tau^{k/2}+2^{-\kappa k/2}\le 2^{-\kappa k/4}.
\]
The first term covers at least \(\lceil k/2\rceil\) agreements by minimality
and a union bound, and the second uses \eqref{alarm}. For the inequality,
divide by the right side. Both summands decrease in \(k\) for large \(l\)
and their sum at \(k=2\) tends to \(2^{-\kappa/2}<1\).
Since a positive answer guarantees no alarm, \(I(B';Y)\ge p\kappa k/4\).
Now \(h(p)\le p(akl+\log e)\) proves \eqref{bit} in all remaining cases.
The threshold for \(l\) depends only on \(q,\beta_0\).

For the transcript \(T\), the chain rule, padding terminated paths with
constant bits, gives \(H(T)\le l I(T;Y)/(3J)\). In every leaf, for every
partial matching \(S\) on the remaining vertices,
\begin{equation}\label{spread}
 \PP(S\subset M\mid T)\le \tau^{|S|}.
\end{equation}
The number \(r\) of residual edges is \(O(1+x)\), uniformly for all large
\(l\). Fix any member of the leaf as a reference. The probability of
at least \(r/2\) agreements on the residual edges is at most \(2^r\tau^{r/2}\).
Under the leaf mixture the probability of no alarm on the reference is
at most \(2^r\tau^{r/2}+2^{-\kappa r/2}\). Under the reference law it is
one. Hence every divergence to the leaf mixture is at least
\(\kappa r/2-1\) for large \(l\), whereas their average is at most \(Jx\)
by \eqref{center}. Taking \(l\) a large constant, we also obtain a uniform
bound on \(\log N=H(T)+H(M\mid T)\) for bounded \(x\), since a leaf
contains at most \(F_c(r)\) members.

\subsection{Cancellation of the extremal excess}
We may assume \(x\) large and take \(l=\ell=\log x\). For any nonempty
\(\A\subseteq\F\), put \(g_\A=Jy\le Jx\) and \(b_\A=\log(N/|\A|)\).
By Markov's inequality at least a fraction \(1/(Jy+1)\) have divergence
at most \(Jy+1\) from the mixture of \(\A\). They also inherit the original
centre. Taking \(z=\min(x,y+1/J)\) in the definition of \(B\) gives
\begin{equation}\label{record}
 \log|\A|\le B+\ph(y)+O(\ell),\qquad
 b_\A\ge\ph(x)-\ph(y)-O(\ell)\ge (x-y)\log(cx/e)-O(\ell).
\end{equation}
Indeed \(\ph(z)-\ph(y)\le O(\ell)\) by the upper bound on the derivative
and continuity at zero. The last inequality uses convexity on \([0,x]\).

Average over the leaves. Since
\(I(M;Y\mid T)=g_\F-I(T;Y)\), we obtain
\[
 I(T;Y)\le J\,\frac{H(T)+O(\ell)}{\log(cx/e)}.
\]
Together with \eqref{bit} this implies \(H(T)=O(\ell)\). A leaf \(\C\)
of probability at least \(2^{-H(T)}\) therefore satisfies
\begin{equation}\label{leaf}
 b_\C=O(\ell),\qquad x-O(1)\le r\le C_* x,\qquad
 \PP_\C(S\subset M)\le x^{-a|S|}.
\end{equation}
For the lower bound on \(r\), use \(\log F_c(r)\ge\ph(x)-O(\ell)\).
Stirling's formula first gives \(r\ge x/2\), and then
\(\ph'(u)=\log(cu)\) gives the claim. Constants here depend only on
\(q,\beta_0\). We keep the same residual vertices throughout the next
section, even if a further restriction forces more common edges.

\section{Localisation by alternating cycles}\label{cyc}
Let \(C(S,m)\) count alternating cycles in the union of a partial
matching \(S\) and a perfect matching \(m\), counting a shared edge as a
cycle of length one. Length counts edges of one kind. For independent
uniform perfect matchings \(P,P'\) of size \(s\),
\begin{equation}\label{generating}
 A_s(w)=\E w^{C(P,P')}=\prod_{i=1}^s\left(1+\frac{w-1}{D_i}\right)
 \le (s+1)^{O_w(1)}\qquad (w\ge1).
\end{equation}
Fix a reference and expose a partner. With probability \(1/D_s\)
we remove a double edge. Otherwise join the two former reference
partners. In each case the remaining random matching is uniform.
We set \(A_0(w)=1\) and \(A_s(0)=0\) for \(s>0\).

\subsection{Restrictions and prescribed edges}
Start from \(\C_0=\C\) and define
\[
 d_i(m)=D(P_m\Vert\mix{\C_i}),\qquad
 \C_{i+1}=\{m\in\C_i:d_i(m)\le Jx+H_*\},\qquad
 Z_i(S)=\E_{\C_i}q^{C(S,M)} .
\]
Divergences here use the entire observation. For the first
\(\lceil\ell\rceil+2\) restrictions one can retain at least half the
members at every step with \(H_*\) depending only on \(q,\beta_0\).
Indeed, inductively \(b_{\C_i}\le b_\C+i=O(\ell)\).
Let \(\A=\{m\in\C_i:d_i(m)<Jx\}\) and \(p=|\A|/|\C_i|\).
If \(p>0\), \eqref{center} and \eqref{record} with \(g_\A=Jy\) give
\[
 \E_{\C_i}(Jx-d_i)_+\le pJ(x-y)
 \le pJ\,\frac{b_\C+i+\log(1/p)+O(\ell)}{\log(cx/e)}=O(1).
\]
If \(p=0\) the left side vanishes. As \(\E_{\C_i}d_i\le Jx\),
the same bound applies to \(\E_{\C_i}(d_i-Jx)_+\).
Take \(H_*\) twice a positive uniform bound and apply Markov's inequality.

\begin{lem}\label{prescription}
For \(S\) a residual partial matching of size \(s\le x/8\),
\begin{equation}\label{cylinder}
 \log\PP_{\C_{i+1}}(S\subset M)
 \le -[\ph(x)-\ph(x-s)]+O\big(\ell(1+\log Z_i(S))\big).
\end{equation}
\end{lem}
\begin{proof}
Assume the fibre \(\A\) in \(\C_{i+1}\) is nonempty and write
\(g_\A=Jy\). Put \(U_S=\prod_{e\in S}R(Y_e)\), where
\(R(a,b)=W(a,b)/(\mu(a)\nu(b))\). Then
\(\E_{\mix{\A}}\log U_S=sJ\). For any candidate \(m\) we claim
\begin{equation}\label{trace}
 \E_{P_m}U_S\le 2^q q^{C(S,m)} .
\end{equation}
For independent pairs, integrate against the product of the vertex
marginals, inserting a factor \(R\) on each true edge as well.
Paths contribute one by successively summing over endpoints. On a
cycle of length \(k\), split each vertex mass between its two incident
edges to get \(\operatorname{tr}((BB^{\mathsf T})^k)\), where locally
\(B_{ab}=W(a,b)/\sqrt{\mu(a)\nu(b)}\), as in \cite[eq.~(22)]{JWX}.
The operator norm is at most one by Cauchy--Schwarz under \(W\).
Symmetry permits either alternating orientation when \(c=2\).

For a histogram at most \(v\le2s\le t/2\) left positions are involved
by \eqref{leaf}. The probability of any word on them is at most \(2^q\)
times its probability under independent sampling, even for rare letters.
Indeed let \(N_i=t\pi_i>0\), let \(m_i\) be the proposed counts, and let
\(k\) of these counts be positive. The ratio is zero if any \(m_i>N_i\).
Otherwise, writing \((N)_m=N!/(N-m)!\) and
\(G(z)=\int_0^z\ln(1-u)\,du\), monotonicity of the integrand gives
\[
 N G(m/N)\le\ln\frac{(N)_m}{N^m}
 \le N G((m-1)_+/N)\qquad(0\le m\le N).
\]
The upper estimate omits the initial zero summand. Concavity gives
\[
 \ln\left(\frac{t^v}{(t)_v}\prod_i\frac{(N_i)_{m_i}}{N_i^{m_i}}\right)
 \le t[G((v-k)/t)-G(v/t)]\le k\ln 2.
\]
Apply this comparison to the nonnegative function \(U_S\) and use
the independent calculation with diagonal pair law.

Comparing with the probability measure of density
\(U_S/\E_{\mix{\C_i}}U_S\) relative to \(\mix{\C_i}\), then applying
\eqref{center} and the restriction on \(d_i\), gives
\[
 sJ-\log Z_i(S)-q\le D(\mix{\A}\Vert\mix{\C_i})
 \le Jx+H_*-Jy.
\]
Hence \(y\le x-s+O(1+\log Z_i(S))\) and \(y\le x\).
The maximum of \(\ph\) on an interval starting at zero occurs at an
endpoint, and \(\ph'\) is \(O(\ell)\) on \([x-s,x]\).
Apply \eqref{record} and add \(b_{\C_{i+1}}=O(\ell)\) to the bound on
\(\log(|\A|/N)\).
\end{proof}

\subsection{Increasing the reference size}
Let a reference \(R_0\) have \(h\) edges and take an integer \(H\ge\theta h\),
where \(0<\theta\le1\) is fixed. The shortest
\(\lfloor\theta C\rfloor\) of the \(C=C(R_0,m)\) cycles have total length
at most \(H\), by averaging. With \(w=q^{1/\theta}\) their union alone
has weight at least \(q^{C-1/\theta}\). Summing over unions including the
empty one gives
\begin{equation}\label{thin}
 Z_i(R_0)\le q^{1/\theta}
 \sum_{s=0}^{\min(h,H)}
 \sum_{\substack{P\subset R_0\\ |P|=s}}
 \sum_{T\text{ perfect on }V(P)}
 w^{C(P,T)}\PP_{\C_i}(T\subset M).
\end{equation}
Here \(V(P)\) denotes the endpoints of \(P\). If \(T\subset m\) is
perfect on \(V(P)\), these vertices are closed under both matchings.
At size \(s\) the weights alone sum to \(\binom hs F_c(s)A_s(w)\).

\begin{prop}\label{coarse}
For the original leaf in \eqref{leaf},
\[
 r=x+O(\ell^2),\qquad
 \log(F_c(r)/|\C|)=O(\ell^3).
\]
\end{prop}
\begin{proof}
Choose \(0<\gamma<1/8\) so small that
\(L_\gamma=\log(1/(1-\gamma))<J_0/2\). Put
\(h_0=\lfloor x^{a/2}\rfloor\) and
\(h_{i+1}=\min(2h_i,\lfloor\gamma x\rfloor)\).
Let \(p\) first satisfy \(h_p=\lfloor\gamma x\rfloor\). For large \(x\),
\(p+1\le\lceil\ell\rceil+2\).

First suppose \(h\le h_0\). Fix an integer \(L>2/a\). With fewer than
\(L\) cycles the weight is at most \(q^L\). Otherwise the union of
all cycles appears in the sum in \eqref{thin} with \(\theta=1\), \(H=h\),
\(s\ge L\), with weight \(q^C\). Since
\(\PP_{\C_i}(T\subset M)\le2^i x^{-as}\), for all \(i\le p+1\),
\[
 Z_i(R_0)\le q^L+2^i\sum_{s=L}^h (2hx^{-a})^s A_s(q)
 \le q^L+O_{q,L}(x^{1-aL/2}).
\]
Here \(2^i\le8x\), \(\binom hs F_c(s)\le(2h)^s\),
\(2hx^{-a}\le2x^{-a/2}\), and \eqref{generating} is polynomial in \(s\).
Thus
\begin{equation}\label{tiny}
 \log Z_i(R_0)=O(1)\qquad (h\le h_0).
\end{equation}

We now prove for a fixed \(K\) that
\begin{equation}\label{double}
 \log Z_i(R_0)\le K\ell\qquad(h\le h_i,\ 0\le i\le p).
\end{equation}
The base case follows from \eqref{tiny}. Apply \eqref{thin} at \(i+1\)
with \(H=h_i,\ \theta=1/2,\ h\le h_{i+1}\).
By \eqref{cylinder}, \eqref{tiny} and the induction hypothesis, each
probability is bounded above by
\[
 [c(x-s)]^{-s}
 \begin{cases}
  2^{K_0\ell},&s\le h_0,\\
  2^{K_1(1+K)\ell^2},&s>h_0 ,
 \end{cases}
\]
Indeed \(\ph(x)-\ph(x-s)\ge s\log(c(x-s))\).
The constants \(K_0,K_1\) are independent of \(i,K\).
As \(\binom hs F_c(s)\le(ch)^s\), the geometric factor is at most
\((\gamma/(1-\gamma))^s\). The extra \(A_s(q^2)\) is polynomial.
The first sum is \(O(2^{K_0\ell})\). Once \(K>K_0+1\) is fixed,
the second is \(o(1)\) since \(h_0/\ell^2\to\infty\).
The threshold for \(x\) is uniform over the iterations.

For \(s\le h_p\), \eqref{cylinder} now implies
\[
 \PP_{\C_{p+1}}(T\subset M)\le
 \frac{F_c(r-s)}{F_c(r)}
 2^{O(\ell^2)+L_\gamma(r-x)_+},\qquad
 L_\gamma=\log\frac1{1-\gamma}.
\]
Up to \(O(\ell)\) by Stirling's formula,
\(\log(F_c(r)/F_c(r-s))=\ph(r)-\ph(r-s)\).
The derivative of \(\ph(u)-\ph(u-s)\) is \(\log(u/(u-s))\).
It is nonnegative, and at most \(L_\gamma\) for \(u\ge x\).
Thus only the positive part of \(r-x\) enters.

Take a full reference on the \(r\) residual edges in \eqref{thin}
with \(H=h_p\) and \(\theta=\gamma/(2C_*)\), enlarging \(C_*\) to at
least one. Then \(\theta r\le\gamma x/2\le h_p\). The remaining sum
is polynomial apart from the common exponential factor, since
\[
 \binom rs\frac{F_c(s)F_c(r-s)}{F_c(r)}
 =\begin{cases}1&c=1,\\
 \binom rs^2/\binom{2r}{2s}\le1&c=2.\end{cases}
\]
Consequently \(\log Z_{p+1}(R_0)\le O(\ell^2)+L_\gamma(r-x)_+\).

For each \(m\in\C_{p+1}\) take its full residual matching as \(S\).
For \(s=r\) we may replace \(2^q\) in \eqref{trace} by \(2^{O_q(\ell)}\).
Indeed for histograms with \(t\ge4r\) the same proof applies.
If \(r\le t<4r\), condition the entire independent word on its mean
counts. This type has probability at least \((t+1)^{-q}\). Moving
a unit from a count above its mean to one below increases the type
probability, and there are at most \((t+1)^q\) types.
The density comparison in Lemma~\ref{prescription}, now applied to each
\(P_m\) against the current mixture and averaged, gives
\[
 Jx\ge g_{\C_{p+1}}\ge rJ-O(\ell^2)-L_\gamma(r-x)_+ .
\]
The choice of \(\gamma\) gives the upper bound on \(r\).
The lower bound and the log cardinality estimate follow from
\eqref{leaf} and Stirling's formula. We return to \(\C\) itself.
The subsequent restrictions were used only to estimate \(r\).
\end{proof}

\section{Sampling edges and resolving levels}\label{samp}
Consider an arbitrary probability law \(\rho\) on perfect matchings of
size \(n\), the uniform law \(U\), \(f=d\rho/dU\), and
\(\Lambda=1+\log\norm f^2\), with the norm taken under \(U\).
For fixed \(0<a'<1\) and \(A_*>0\) the assumptions of interest are
\begin{equation}\label{prereq}
 \Lambda=O((\log n)^{A_*}),\qquad
 p_S=\PP_\rho(S\subset M)\le n^{-a'|S|}.
\end{equation}
The inclusion bound is imposed on every partial matching \(S\).
With \(n=r\) the uniform law on the residual matchings of \(\C\)
satisfies these conditions for \(A_*=3,\ a'=a/2\), by
Proposition~\ref{coarse} and \eqref{leaf}. Indeed the common removed
edges determine a unique extension, so \(\norm f^2=F_c(n)/|\C|\).
Below, uniformity in \eqref{prereq} includes fixing the implied constant.

A uniform sample of \(j\) edges from \(M\sim U\) is uniform on partial
matchings of size \(j\). Using probability inner products on both spaces, put
\[
 T_j g(S)=\E_U[g(M)\mid S\subset M],\qquad
 T_j^*h(M)=\binom nj^{-1}\sum_{S\subset M,\ |S|=j}h(S),\qquad
 \alpha_j=\frac{F_c(n-j)}{F_c(n)}.
\]
Thus \(\alpha_j\) is the uniform inclusion probability.

\begin{lem}\label{sample}
For integers \(m\ge1,\ k\ge2,\ km\le n/2\), the inclusion bound in
\eqref{prereq} alone implies, with \(C\) absolute,
\[
 0\le\ln\norm{T_m f}^2\le
 \frac{(\Lambda-1)\ln2}{k}+Ckm^2 n^{-a'} .
\]
Under both conditions in \eqref{prereq}, uniformly for
\(1\le m\le n^{a'/2}/\sqrt\Lambda\) and large \(n\),
\[
 \norm{T_m(f-1)}^2\le C' m\sqrt{\Lambda/n^{a'}}.
\]
\end{lem}
\begin{proof}
Set \(X(M)=\sum_{S\subset M,\ |S|=m}p_S\).
Then \(\E_U X=A=\binom nm\alpha_m\) and
\(\E_\rho X/A=\norm{T_m f}^2\) since \(T_m f(S)=p_S/\alpha_m\).
Expand the \(k\)-th moment of \(X\) under \(U\). At any stage the union
\(P\) of compatible partial matchings has \(u\le(k-1)m\) edges.
The next choices \(S\) sharing \(i\) edges with \(P\) have total weight
at most \(\binom ui n^{-a'i}\binom{n-i}{m-i}\), since
\(\sum_{S\supset I,\ |S|=m}p_S=p_I\binom{n-i}{m-i}\) for each \(i\)-set
\(I\subset P\). The conditional chance of inclusion is zero for a conflict
and otherwise \(F_c(n-u-m+i)/F_c(n-u)\). Dividing by \(\alpha_m\) leaves
\(m\) numerator factors at most \(cn\) and \(m-i\) denominator factors
at least \(c(n-u-m)\). As \((u+m)/n\le1/2\), the ratio is at most
\((cn)^i\exp(2(u+m)m/n)\). The extension sum divided by \(A\) is at most
\[
 e^{2(u+m)m/n}\sum_{i=0}^m\binom ui n^{-a'i}
       \frac{(m)_i}{(n)_i}(cn)^i
 \le e^{2km^2/n}(1+cmn^{-a'})^u\le e^{4km^2 n^{-a'}}.
\]
Here \((m)_i/(n)_i\le(m/n)^i\). Iteration for the \(k\) choices,
H\"older's inequality and interpolation give
\[
 \E_\rho X\le \|f\|_{k/(k-1)}(\E_U X^k)^{1/k}
       \le \norm{f}^{2/k}A e^{4km^2 n^{-a'}} .
\]
The lower bound follows from \(\E T_m f=1\). For the second claim take
\(k=\max(2,\lceil n^{a'/2}\sqrt\Lambda/m\rceil)\). Then
\(km\le2n^{a'/2}\sqrt\Lambda=o(n)\). The upper bound on the logarithm is
\(O(m\sqrt{\Lambda/n^{a'}})=O(1)\). Use \(e^z-1=O(z)\) on bounded
nonnegative intervals and \(\norm{T_m(f-1)}^2=\norm{T_m f}^2-1\).
\end{proof}

\subsection{An elementary comparison across levels}
Let \(V_j=\operatorname{im}T_j^*\), the span of inclusion indicators
of size \(j\). Summing over extensions shows these spaces are nested.
Moreover \(V_n\) is the whole space. Write \(W_0=V_0\),
\(W_j=V_j\cap V_{j-1}^\perp\) for \(j\ge1\) and \(f_j=\proj_{W_j}f\).
These levels are distinct from the edge law \(W\). For \(1\le j\le u\le n\)
define
\[
 b_j(u)=1+\frac{j(u-j)}{(n-j)D_{n-j}}\quad (j<n),
 \qquad b_n(n)=1.
\]
\begin{lem}\label{levels}
For every real function \(f\) and \(1\le m\le n\),
\begin{equation}\label{level}
 \sum_{j=1}^m \frac{\binom mj}{\binom nj}
 \frac{b_j(n)}{b_j(m)}\,\norm{f_j}^2
 \le \norm{T_m(f-\E_U f)}^2 .
\end{equation}
All ratios \(b_j(n)/b_j(m)\) are at least one.
\end{lem}
\begin{proof}
Every self-adjoint operator equivariant under vertex permutations
(preserving the two parts if \(c=1\)) preserves the spaces \(V_j,W_j\).
Indeed, its value on the indicator of a prescribed \(j\)-edge matching
\(P\), evaluated at \(M\), depends only on the edges of \(M\) internal
to \(V(P)\). All extensions with the same internal edges are related by
permutations outside \(V(P)\). Extend the resulting function arbitrarily
to unrealised patterns and expand by inclusion-exclusion in indicators
of at most \(j\) edges. Self-adjointness gives invariance of \(W_j\).
In particular \(T_u^*T_u\) preserves the levels. Thus \(T_u\) sends them
to mutually orthogonal spaces and annihilates levels above \(u\).

For \(g\in W_j\), write \(h=T_jg\). With \(j-1\) edges and a fresh endpoint
fixed, the sum of \(h\) over all possible partners is zero. Indeed the
corresponding events partition the prescribed \((j-1)\)-edge event and
all have the same uniform probability. We call this the harmonic condition.
If \(|S|=j,\ I\subset S,\ |I|=j-l,\ B=V(S)\setminus V(I)\), then
\begin{equation}\label{harm}
 \sum_{\substack{|P|=l\\ V(P)\cap V(S)=\varnothing}}h(I\cup P)
 =\sum_{P\text{ perfect on }B}h(I\cup P).
\end{equation}
Order the \(l\) edges and orient them if necessary. Among distinct endpoints
outside \(V(I)\), exclude \(B\) by inclusion-exclusion in the \(2l\) slots.
Any term with a free slot vanishes by the harmonic condition. The sole
remaining term uses only \(B\), with positive sign. Multiplicities on both
sides coincide.

For \(j\le u\le n\) let \(R\) be a uniform sample of \(u\) edges and set
\(Y_u(R)=\sum_{S\subset R,\ |S|=j}h(S)\).
In the square fix the first \(S\). For a second set with \(j-l\) edges
in common the chance of including the remaining \(l\) compatible edges
given \(S\subset R\) is
\[
 d_l(u)=\frac{(u-j)_l}{(n-j)_l}\,
       \frac{F_c(n-j-l)}{F_c(n-j)}
\]
when \(l\le u-j\), and zero otherwise. By \eqref{harm} the sum of the
second coefficients is \((B_l h)(S)\), where
\[
 (B_l h)(S)=\sum_{\substack{I\subset S\\|I|=j-l}}
     \sum_{P\text{ perfect on }V(S)\setminus V(I)}h(I\cup P).
\]
Each \(B_l\) is positive semidefinite. For each fixed support and each
\(I\) its contribution is an all-ones block on the extensions within
that support. Its row sum \(\binom jl F_c(l)\) bounds its norm. Hence
\[
 \E Y_u^2=\binom uj\sum_{l=0}^j d_l(u)\pr{h,B_l h}.
\]
Write \(R_u=\sum_l d_l(u)B_l\). Since \(B_0=I\) and \(B_1=jI\)
there is a contribution \(b_j(u)I\) from the first two terms.
For \(j<n,\ l\ge2,\ d_l(n)>0\), put \(z=(m-j)/(n-j)\). Then
\[
 \frac{d_l(m)}{d_l(n)}\le z\le
 \frac{1+zj/D_{n-j}}{1+j/D_{n-j}}=\frac{b_j(m)}{b_j(n)}.
\]
For \(l>m-j\) the numerator is zero. Terms with \(d_l(n)=0\) vanish
for all \(u\). In the order of quadratic forms we obtain
\[
 R_m\preceq\frac{b_j(m)}{b_j(n)}R_n .
\]
For \(j=n\) we have \(m=n\) and \(R_m=R_n=I\).

The operator \(T_j^*T_j\) is positive definite on \(V_j=(\ker T_j)^\perp\).
For \(f_j\ne0\) choose \(g=(T_j^*T_j|_{W_j})^{-1}f_j\), so
\(h=T_j g\) satisfies \(T_j^*h=f_j\). As \(Y_n=\binom nj f_j\),
\[
 \E Y_m^2\le\binom mj\binom nj\frac{b_j(m)}{b_j(n)}\norm{f_j}^2.
\]
Sampling \(m\) edges and then \(j\) of these is equivalent to sampling
\(j\) directly. Thus
\[
 \pr{T_m f_j,Y_m}=\binom mj\pr{f_j,T_j^*h}
 =\binom mj\norm{f_j}^2 .
\]
Cauchy--Schwarz gives the desired bound for \(\norm{T_m f_j}^2\).
Sum by orthogonality.
\end{proof}

For \(m=j=1,\ n\ge2\) equality holds. Indeed polarising the second moment
at \(u=n\) on \(T_1W_1\) gives \(T_1T_1^*=b_1(n)I/n\) there, using
invariance. For general \(m\) the bound may be strict. When \(c=1,n=3,m=2\)
the sample determines the permutation but the coefficient for \(j=1\)
is \(4/5\). Appendix~\ref{app} gives the exact minima.

\section{Colouring with prescribed multiplicities}\label{colour}
Fix \(Q\ge2\) and a vector \(v\) of \(Q\) nonnegative counts summing to
\(n\). Colour the edges uniformly with multiplicities \(v\), giving
both endpoints the edge colour. When \(c=2\), also give each edge
opposite endpoint signs using an independent fair coin. When \(c=1\)
the vertex part determines the sign. Let \(L_v g\) be the conditional
expectation of \(g(M)\) given the observed word under \(U\), and set
\(K_v=L_v^*L_v\). The density of the word under \(\rho\) relative to
its law under \(U\) is \(L_v f\). Thus \(\norm{L_v(f-1)}^2\) is the
chi-squared divergence of the two observation laws.

\begin{prop}\label{weak}
Under \eqref{prereq}, uniformly over all types \(v\) with \(Q\) fixed,
\[
 \norm{L_v(f-1)}^2\ll_Q\sqrt{\Lambda n^{-a'}}=o(1).
\]
\end{prop}
\begin{proof}
By the invariance argument of Lemma~\ref{levels}, \(K_v\) preserves the
levels. In particular \(L_vW_i\perp L_vW_j\) for \(i\ne j\). Kernels on
matchings below are relative to the probability measure \(U\).

\bpar{High levels.}
Put \(Q'=cQ\) and \(K(M,M')=(Q')^{C(M,M')}\). Write
\(A_0'=n!/\prod_i v_i!\). The number \(A\) of words compatible with
one matching is \(A_0'\) for \(c=1\) and \(2^n A_0'\) for \(c=2\).
The total number \(B\) of possible words is \((A_0')^2\) in the former
case and \((2n)!/\prod_i(v_i!)^2\) in the latter.
By symmetry the word is uniform under \(U\). Thus \(K_v(M,M')\)
is \(B/A^2\) times the number of words of type \(v\) compatible with both.
Each cycle admits \(Q\) colours and, for \(c=2\), two alternating sign
assignments, including on a double edge. Consequently
\begin{equation}\label{domination}
 K=\sum_v (A^2/B)K_v,\qquad K_v\preceq K .
\end{equation}
Indeed the weights are one for \(c=1\) and \(4^n/\binom{2n}n\ge1\)
for \(c=2\), and all terms are positive semidefinite.
Such cycle kernels occur in Weingarten calculus \cite{CM,ZJ}.

The same \(K\) counts unsigned words in \(Q'\) colours constant on each cycle.
It is a sum of outer products of compatibility indicators. Each indicator
lies in \(V_{\lfloor(1-1/Q')n\rfloor}\). For a realisable word one can
sum over all internal pairings of all colours except a largest class.
The remaining edges are forced to lie in that class. Unrealisable words
contribute zero.

Completing a prescribed \(j\)-edge matching \(S\) uniformly and contracting
the alternating paths it forms with \(M\) gives
\[
 (K\ind_{\{S\subset\cdot\}})(M)
 =\alpha_j A_{n-j}(Q') (Q')^{C(S,M)} .
\]
The paths induce a reference matching on the remaining vertices, also in
the bipartite case. Expanding over subsets of the completed cycles gives
\[
 (Q')^{C(S,M)}=\sum_{P\subset S}\ \sum_{T\text{ perfect on }V(P)}
 (Q'-1)^{C(P,T)}\ind_{\{T\subset M\}},
\]
where the empty term is one. For \(g\in W_j\) integration against \(g\)
kills all terms with fewer than \(j\) edges. By self-adjointness,
\[
 (T_j Kg)(S)=A_{n-j}(Q')\alpha_j
 \sum_{T\text{ perfect on }V(S)}(Q'-1)^{C(S,T)}(T_jg)(T).
\]
The inner matrix is symmetric with row sum \(F_c(j)A_j(Q'-1)\).
Apply this identity to an eigenvector on \(W_j\) and use injectivity
of \(T_j\) there. By \eqref{generating} and
\(\binom nj\alpha_j F_c(j)\le1\) from Section~\ref{cyc},
\begin{equation}\label{high}
 \|K|_{W_j}\|_{\rm op}\le
 A_{n-j}(Q')A_j(Q'-1)\alpha_j F_c(j)
 \le (n+1)^{O_Q(1)}\binom nj^{-1}.
\end{equation}
Take \(k=\lceil(\log n)^{A_*+1}\rceil\).
For \(k<j\le(1-1/Q')n\) we have \(\binom nj\ge\binom nk\) for large
\(n\). Above this range the form vanishes by \eqref{domination}.
For \(g_>=\sum_{j>k}f_j\), \eqref{domination} and \eqref{high} give
\[
 \norm{L_v g_>}^2\le (n+1)^{O_Q(1)}\binom nk^{-1}\norm f^2=o(n^{-2}).
\]
Indeed \(\log\binom nk\ge k\log(n/k)\) dominates
\(\Lambda+O_Q(\log n)\).

\bpar{Low levels.}
For \(1\le j\le n/2\) we claim the more precise estimate
\begin{equation}\label{low}
 \|K_v|_{W_j}\|_{\rm op}\le (2cQ)^j/\big(2\binom nj\big) .
\end{equation}
Fix \(S\) of size \(j\), with \(D=V(S)\). From \(M\) generate the word,
then draw a posterior \(M'\) under the uniform prior by pairing the two
sign classes uniformly within each colour. The probability of \(S\subset M'\)
depends only on \(P=M|_D\), the internal pattern. Denote it by \(a_S(P)\).
All legal partial patterns are realisable since \(2j\le n\).

Assign colours to the edges of \(S\) in one of \(Q^j\) ways with counts
\(j_i\). If the requirements on edges of \(M\) are consistent, at least
\(j_i\) distinct edges must receive colour \(i\), since each covers at most
two vertices. Prescribing only \(j_i\) of these, chosen before colouring,
has probability \(\prod_i(v_i)_{j_i}/(n)_j\). Counts \(j_i>v_i\) are
impossible. The posterior chance of \(S\subset M'\) is zero for incompatible
signs and otherwise \(\prod_i1/(v_i)_{j_i}\) given the required colours. Thus
\[
 0\le a_S(P)\le Q^j/(n)_j .
\]
Expand \(a_S(P)=\sum_{T\subset P}b_S(T)\) by subset inversion.
For \(|T|=j\) there are \(2^{j-1}\) terms of each sign, whence
\(\card{b_S(T)}\le2^{j-1}Q^j/(n)_j\).
Only full \(T\) on \(D\) survive against \(g\in W_j\), giving
\[
 (T_j K_v g)(S)=\sum_{T\text{ perfect on }D} b_S(T)\,(T_j g)(T).
\]
The conditioning factor \(1/\alpha_j\) cancels the inclusion probability
of \(T\). Row and column sums in absolute value are bounded by
\(2^{j-1}Q^j F_c(j)/(n)_j\), since each support block has \(F_c(j)\)
rows and columns. Applying the identity to an eigenvector proves
\eqref{low}, since \(F_c(j)\le c^j j!\).

\bpar{Combining the estimates.}
Put \(m=\lfloor n^{a'/2}/\sqrt\Lambda\rfloor\). Then \(k=o(m)\) and
\(\norm{T_m(f-1)}^2=O(1)\) by Lemma~\ref{sample}. Orthogonality,
\eqref{low} and \eqref{level} give, for any fixed \(s\ge1\),
\begin{equation}\label{fixedstart}
 \sum_{j=s}^k\norm{L_v f_j}^2\le
 \max_{s\le j\le k}\frac{(2cQ)^j}{2\binom mj}
 \,\norm{T_m(f-1)}^2=O_{Q,s}(m^{-s}).
\end{equation}
The maximum is at \(s\) for large \(n\), since the ratio of successive
terms is \(2cQ(j+1)/(m-j)\). Taking \(s=1\) and adding the high levels
proves the proposition.
\end{proof}

\section{The cost of a uniform completion}\label{count}
\subsection{Reduction to the uniform law}
Return to \(\C\) and its \(n=r\) residual edges. Let \(P_\rho,P_U\)
be the observation laws on the remaining vertices under the leaf and the
uniform completion law, respectively. In the independent model first draw
the type of the edge colours, using ordered pairs for \(c=1\) and unordered
pairs for \(c=2\). This type is independent of the matching. Conditional on
it, apply Proposition~\ref{weak} with at most \(q^2\) symbols. In the
nonbipartite model fix an order on colours and give the smaller colour of
a pair to the positive endpoint. Symmetry of \(W\) gives the desired law.
Signs for equal colours may be ignored. For a histogram first sample the
hypergeometric counts on the \(n\) residual left positions. Conditional
on these counts use the same proposition with \(c=1\).

By the chain rule, data processing and \(D(P\Vert Q)\le\log(1+\chi^2(P,Q))\),
\[
 D(P_\rho\Vert P_U)=O_q(\sqrt{\Lambda n^{-a'}})=o(1).
\]
Under uniform completion, by symmetry each residual matching produces
the same divergence from \(P_U\), equal to the mutual information \(G_n\)
of that experiment. For a histogram, \(G_n\) also depends on \(t\), and
the residual left law is still exchangeable. Using \eqref{center} on the
residual observation alone gives
\begin{equation}\label{critical}
 Jx\ge g_\C\ge I_\rho(M;Y_{\rm res})=G_n-D(P_\rho\Vert P_U)=G_n-o(1).
\end{equation}
This argument does not require independence from the colours on removed
edges.

\subsection{Entropy of counts}
Suppose \(Z\) is a vector of random counts summing to \(m\), with mean
\(m\pi\) on \(k\) positive symbols and \(\Var Z_i\le C m\pi_i\).
For \(\widehat\pi=Z/m\), the chi-squared upper bound gives
\[
 m\E D(\widehat\pi\Vert\pi)
 \le(\log e)\sum_i\frac{\Var Z_i}{m\pi_i}=O_{C,k}(1),
 \qquad
 m\E H(\widehat\pi)=mH(\pi)-O_{C,k}(1).
\]
By Stirling's formula on positive counts and \(0!=1\),
\[
 \log\binom m{Z}= mH(\widehat\pi)
   +\tfrac12\log m-\tfrac12\sum_i\log(Z_i\vee1)+O_k(1).
\]
The expectation is therefore at least
\(mH(\pi)-(k-1)\log m/2-O_{C,k}(1)\). For fixed \(\pi\) this estimate
is exact up to \(O_{C,\pi}(1)\), since outside a set of probability
\(O_{C,\pi}(1/m)\) every count exceeds half its mean.

\bpar{Prescribed histogram.}
Given the left word, the right word under \(U\) is uniform on its type.
Hence \(G_n=\E\log\binom nZ\), with residual hypergeometric counts and
\(\Var Z_i\le n\pi_i\). For fixed frequencies, uniformly over admissible
\(t\ge n\),
\begin{equation}\label{free}
 G_n=nJ-\tfrac d2\log n+O_{\rm law}(1).
\end{equation}
For varying frequencies the lower bound holds with an \(O_q(1)\) error.

\bpar{Independent pairs.}
Now \(Z\) is the vector of vertex colour counts, separate on the two
sides if \(c=1\). It is a sum of \(n\) independent copies of one edge
vector. Set \(p=|\supp\mu|+|\supp\nu|-2\) in the bipartite case and
\(p=|\supp\mu|-1\) otherwise. Given \(Z\), the uniform mixture is
uniform on the corresponding orbit. The mean entropy inside the orbit
is thus the sum of the preceding multinomial expressions with \(m=n,n\)
or the single expression with \(m=2n\). The variance bound holds with
\(C=2\), as a single edge contributes at most two to any count.
Subtracting the conditional entropy \(nH(W)\) yields
\[
 G_n=nJ-\tfrac p2\log n+H(Z)+O_{\rm law}(1).
\]
Again the lower bound, retaining \(p\) and \(H(Z)\), is uniform with
error \(O_q(1)\).

Let \(h\) be the affine dimension of the support of one edge vector.
For a fixed law, \(H(Z)=(h/2)\log n+O_{\rm law}(1)\).
For the upper bound project the sums injectively onto \(h\) coordinates
of variance \(O(n)\), choosing independent coordinate functionals on the
direction space. Each integer coordinate has entropy at most
\(\frac12\log n+O(1)\), by adding independent uniform noise on \([0,1]\)
and using the Gaussian entropy bound at fixed variance.

For the lower bound choose \(h+1\) affinely independent atoms. Condition
on the positions hitting this set and all values outside it. Given \(u\)
hits, their multiplicities are recoverable from the sum and have a
multinomial law with fixed positive probabilities. Their entropy is
\((h/2)\log(u\vee1)+O_{\rm law}(1)\), by subtracting the mean log type
size from the word entropy as computed above. With probability
\(1-O_{\rm law}(1/n)\), \(u\) is at least a positive constant times \(n\).
This proves the claim, including \(h=0\).

The columns indexed by support edges have a one at each endpoint and a
two on a loop. The affine dimension is the rank minus one, since each
column sums to two. The left kernel consists of vectors satisfying
\(z_i+z_j=0\) along every edge. There is one degree of freedom per
bipartite component and none on the others. In the bipartite model the
two alphabets are disjoint copies. In both cases \(p-h=d\), giving
\eqref{free}.

\subsection{Finishing the extremal count}
\begin{proof}[Proof of Theorem~\ref{main}]
Uniformly, \(G_n\ge nJ-O_q(\log n)\). From \eqref{critical} and
\eqref{leaf}, \(n\le x+O(\ell)\). Thus
\(B\le\log F_c(n)-\ph(x)+O(\ell)=O(\ell^2)\).
This also improves \(\Lambda\) on the same leaf to \(O(\ell^2)\)
after the comparison. For a fixed law we obtain more precisely
\[
 n\le x+\frac{d}{2J}\ell+O_{\rm law}(1),\qquad
 B\le\frac{d}{2J}\ell^2+O_{\rm law}(\ell).
\]
Here we used \(n=x+O(\ell)\), Stirling's formula and integration of
\(\ph'(u)=\log(cu)\). Since \(x\le X\) and \(d\ge0\), the corresponding
excess bound with \(\log X\) holds for every family at radius \(JX\),
including when the maximising \(x\) stays bounded. All constants are
independent of \(t\).

Under the mean constraint Markov's inequality retains a fraction at least
\(1/(JX+1)\) at radius at most \(JX+1\) around the mixture. Both the loss
in log size and the change in \(\ph\) are \(O(\log X)\).
This proves the upper bounds.

For the fixed-law lower bound take the full matching space at size
\[
 n=X+\frac{d}{2J}\log X-O_{\rm law}(1)
\]
rounded down, to a multiple of the common denominator for histograms.
By \eqref{free} the subtracted constant can be chosen to ensure \(G_n\le JX\).
For every matching \(m\), \(D(P_m\Vert P_U)=G_n\), so the same mixture
serves as a common centre. Stirling's formula gives the required
lower bound for both constraints.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tr}]
Take \(c=2\) and \(W(0,1)=W(1,0)=1/2\), so \(d=J=1\).
The vertices labelled one form a uniform transversal given the matching.
The uniform law on a nonempty admitting list gives radius at most \(b\).
The upper bound follows from Theorem~\ref{main}, and bounded budgets give
bounded counts by Section~\ref{sel} and monotonicity. A bounded nonempty
set of attainable integer counts has a maximum.

For the lower bound take all \(t\)-sets at budget
\(b_t=\log\binom{2t}t-t=t-\frac12\log(\pi t)+O(1/t)\), with \(\pi\)
the circle constant. Write \(B(b)=\Phi_2(b)+\frac12(\log b)^2\) and
\(R(b)=\log N_{\rm tr}(b)-B(b)\) for \(b>0\). At these budgets,
\[
 R(b_t)\ge\log F_2(t)-B(b_t)
 =\frac{1+\log\pi}{2}\log b_t+O(1).
\]
Indeed \(\log F_2(t)=\Phi_2(t)+1/2+O(1/t)\), and the linearisation
error for \(\Phi_2\) is \(O((\log t)^2/t)\). Furthermore,
\[
 b_{t+1}-b_t=\log\frac{2t+1}{t+1}<1,\qquad
 B'(b)=\log(2b)+\frac{(\log e)\log b}{b}.
\]
For \(b_t\le b<b_{t+1}\) the same list remains available. Subtracting
at most \(\log b+O(1)\) gives
\begin{equation}\label{fourth}
 \liminf_{b\to\infty}\frac{R(b)}{\log b}\ge\frac{\log\pi-1}{2}>0,\qquad
 \limsup_{b\to\infty}\frac{R(b)}{\log b}\ge\frac{\log\pi+1}{2}.
\end{equation}
Together with the upper bound this gives \(R(b)=\Theta(\log b)\).
\end{proof}
Both estimates in \eqref{fourth} are lower bounds. They leave open
whether \(R(b)/\log b\) converges and whether a different construction
can improve either constant.

\subsection{Lists for words of fixed composition}
There is a second list interpretation of the same coefficient.
Fix rational frequencies \(\pi\) on \(k\ge2\) positive symbols and
write \(J=H(\pi)\). For each admissible \(t\), give every word \(u\)
of composition \(t\pi\) a list \(\LL(u)\) of at most \(2^{JX}\) words
of that composition. A permutation is admitted if it sends every \(u\)
to a word on its list. Write \(N_\pi(X)\) for the maximum number of
simultaneously admitted permutations, also maximising over \(t\).
\begin{cor}\label{lists}
As \(X\to\infty\),
\[
 \log N_\pi(X)= X\log(X/e)+\frac{k-1}{2H(\pi)}(\log X)^2
                  +O_\pi(\log X).
\]
\end{cor}
\begin{proof}
For a nonempty family the lists are nonempty. Choose the input uniformly,
then a uniformly random entry of its list. Each admitted permutation
has divergence \(\E_u\log|\LL(u)|\le JX\) from this common law.
Theorem~\ref{main} gives the upper bound. For the lower bound take the
entire type as each list at the rounded size in the proof of that theorem.
Its log size is exactly \(G_n\), hence at most \(JX\), and all \(n!\)
permutations are admitted.
\end{proof}
For varying nonempty lists and frequencies satisfying the support assumption, the same centre gives the radius result
of Theorem~\ref{th:stab} with \(x=\E_u\log|\LL(u)|/H(\pi)\).
This includes the action on subsets of a prescribed size by taking
two colours. In that case the mean information is \(H(M(I)\mid I)\)
for a uniform input subset \(I\) independent of \(M\).

\section{Information spent on partner queries}\label{sec:count}
For the counting theorem it sufficed to find one large subfamily
when the excess was maximal. For Theorem~\ref{th:stab} we must handle
arbitrary subfamilies with a deficit, and retain the correct constant
on the transport scale. We now use Theorem~\ref{main} as a bound at
every smaller budget.

Fix \(q,\beta_0\) and choose \(C_E\) so that, with
\(\ex(z)=C_E(\log(2+z))^2\), every uniform family of mean information
\(Jy\), \(0\le y\le z\), satisfies
\begin{equation}\label{eq:linear}
 \log|\A|\le \ph(y)+\ex(z)\le y\log(cz/e)+\ex(z)
 \qquad (z>0).
\end{equation}
This follows from Theorem~\ref{main}, with the bounded-budget case
following by monotonicity. Here \(\A\) denotes the family in question.
As in Section~\ref{sel}, conditioning on an answer determined by the
matching changes its prior and leaves each \(P_m\) unchanged.

\subsection{The cost of revealing a partner}
Write \(R(a,b)=W(a,b)/(\mu(a)\nu(b))\), \(L_0=\log e\), and
\[
 f(z)=\E_W\log\frac{R}{1+z(R-1)}\qquad (0\le z\le1).
\]
At a node choose a vertex, on the left when applicable, and let \(V\) be its partner
with distribution \(p=(p_i)\). Then
\begin{equation}\label{eq:partner}
 I(V;Y)\ge\sum_i p_i f(p_i),\quad
 0\le f(z)\le J,\quad
 f(z)\ge\max\{J-(q-1)L_0z,\ L_0\beta_0(1-z)\}.
\end{equation}
Indeed, writing \(R_i=R(Y_v,Y_i)\), use the posterior predictor proportional
to \(p_iR_i\). Nonnegativity of conditional relative entropy gives the lower
bound \(\E\log(R_V/\sum p_iR_i)\). Conditional on \(V=i\) and on the two true
colours \(a,b\), the mean of \(R_j\) for \(j\ne i\) is one in the independent
model. In the histogram model, when there is another candidate, it is \((t\pi_a-1)/((t-1)\pi_a)\le1\).
This gives the first bound by Jensen's inequality. Convexity of \(f\) and
its endpoint values give the upper bound. The two lower bounds follow from
\(\E_W R\le q\), \(\E_W(1/R)=1-\beta\), and Jensen's inequality applied to
\(-\log(z+(1-z)/R)\). For the first expectation use \(W(a,b)\le\nu(b)\).

For a probability vector \(p\) on \(D\) possible partners, including zero entries, set
\[
 \psi(z)=z\log z-L_0(z-1),\qquad
 K_f(p)=\frac{1}{D}\sum_i\psi(Dp_i),\qquad
 K_d(p)=\frac{1}{D}\sum_{Dp_i\le\sqrt D}\psi(Dp_i),
\]
with \(0\log 0=0\). Thus \(K_f=\log D-H(p)\).
\begin{lem}\label{lem:local}
There exist constants \(\lambda_0,C\) such that, if
\(\lambda_0\le\lambda\le\log D-L_0\), then
\begin{align}
 H(V)&\le \frac{\lambda}{J} I(V;Y)+\log D-\lambda+C\lambda/D,
       \label{eq:basic}\\
 H(V)+K_d(p)&\le \frac{\lambda}{J} I(V;Y)+\log D-\lambda+C\lambda/\sqrt D.
       \label{eq:diffuse}
\end{align}
\end{lem}
\begin{proof}
Let \(K_1=(q-1)L_0/J_0\), \(v=\min(1/8,1/(8K_1))\), and choose the threshold
\(\lambda_0=\max\{4,2\log(1/v),(\log q)/(\beta_0v)\}\).
Consider
\[
 B(z)=\psi(Dz)/D-\lambda z(1-f(z)/J).
\]
For \(z\ge v\), \(\lambda f(z)/J\ge-\log z\) by \eqref{eq:partner}
and \(-\log z\le L_0(1-z)/v\). Thus \(B(z)\ge z(\log D-L_0-\lambda)+L_0/D\).
For \(4/D\le z\le v\), \(z/\log(Dz)\) is increasing and
\(\lambda K_1z/\log(Dz)\le 2K_1v\le 1/4\). Since \(3/2>L_0\),
again \(B(z)\ge0\). At all \(z\), \(B(z)\ge\psi(Dz)/D-K_1\lambda z^2\).
Use this last bound below \(4/D\) for the first assertion and through
\(D^{-1/2}\) for the second, retaining the \(\psi\)-term in the second case.
For either cutoff \(a\), \(\sum_{p_i\le a}p_i^2\le a\).
Sum and use \(\sum_iB(p_i)\le\log D-H(V)-\lambda+(\lambda/J)I(V;Y)\).
\end{proof}

\subsection{Summing the truncated divergences}
Consider any uniform class \(\B\) with \(n\) free edges. Reveal successive
partners until \(m<n\) edges remain, using a fixed order or independent
uniform choices of the next vertex among those remaining, on the left when
applicable. Let \(T\) be the prefix, with random seed conditioned upon if
needed. For every attainable prefix the matching remains uniform on the
corresponding fibre of the original family. Put \(y_z=I(M;Y\mid T=z)/J\).
Then \(y_z\le m\). For independent pairs, the prescribed edges give independent
observations and subadditivity on the remaining vertices gives the claim.
For a histogram the left word is still independent of \(M\), the known outputs
are determined given this word, and the unknown right positions have unconditional
marginals \(\pi\) on the fibre. Hence their conditional entropy given the left
word is at most \(mH(\pi)\). We do not assume a prescribed histogram on the
remaining positions.

Take \(\lambda=\log(cm/e)\ge\lambda_0\). By \eqref{eq:linear}, since \(\ph(y_z)\le\lambda y_z\),
\[
 H(M\mid T)\le(\lambda/J)I(M;Y\mid T)+\ex(m).
\]
With \(s>m\) remaining edges the partner has \(D_s=s\) or \(2s-1\)
candidates, so \(cm\le D_s\le cs\).
Write \(K_{f,s},K_{d,s}\) for its full and truncated conditional divergences,
averaged also over the next pivot vertex when chosen uniformly. Summing
\eqref{eq:diffuse}, using the chain rule, and comparing
\(\sum_{s=m+1}^n\log(cs)\) to its integral gives
\begin{equation}\label{eq:globald}
 \log|\B|+\sum_{s=m+1}^n\E K_{d,s}
 \le\ph(n)+\lambda(g_\B/J-n)+\ex(m)
      +O(\lambda\sqrt n+\log(n/m)).
\end{equation}
Indeed the integral error is at most \(\log(n/m)\) and \(\ph(m)=m\lambda\).
Using \eqref{eq:basic} without the penalty replaces \(\lambda\sqrt n\) by
\(O(\lambda\ln(n/m))\). Continuing to the end and using the exact entropy
chain rule gives
\begin{equation}\label{eq:globalf}
 \sum_{s=m+1}^n\E K_{f,s}\le\log F_c(n)-\log|\B|.
\end{equation}
For random pivots the equalities involve the entropy of partner answers given
the seed. The seed is independent of \(M,Y\). Given the observed history, future
seed variables do not change the conditional law of \(M\).

\section{Localisation with a prescribed deficit}\label{sec:localise}
Take a family \(\F\) of radius at most \(Jx\), and use
\(N=|\F|,\ \ell=\log x,\ \Delta=(\ph(x)-\log N)_+\) as in
Theorem~\ref{th:stab}. For a nonempty subfamily \(\A\) write
\(b_\A=\log(N/|\A|)\). The number \(n\) of free edges of a class
refers to its chosen prescription, so some of them may in fact be fixed.

\begin{prop}\label{prop:localise}
Fix \(C>0\). For any radius family with \(\Delta\le Cx\) there is a
class \(\B\subseteq\F\) with \(n\) free edges such that
\begin{equation}\label{eq:strong}
 b_\B+|n-x|=O_{q,\beta_0,C}(\Delta/\ell+x^{1-\zeta}).
\end{equation}
One may take
\[
 L_q=\log q,\qquad a=\frac{\kappa}{48L_q},\qquad
 \zeta=\frac{aJ_0}{384L_q}>0,
\]
where \(\kappa\) is as in \eqref{alarm}.
\end{prop}
The log size loss must be small relative to the allowed deficit.
The query tree alone may lose order \(\Delta\) bits. We first use
its leaf to locate the free vertices. We then enlarge the class in
the original family, recovering most of the lost bits.

\subsection{Selection without maximising the excess}
Set
\[
 \F_0=\{m\in\F:D(P_m\Vert\mix{\F})\le Jx+1\}.
\]
By Markov's inequality, \(b_{\F_0}\le\log(Jx+1)=O(\ell)\).
Inside \(\F_0\) run the tree of Section~\ref{sel} at \(l=\ell\)
and \(\tau=x^{-a}\), with transcript \(T\).
The original centre works on every fibre. Apply \eqref{eq:linear}
with \(z=x\) on the fibres and average under \(\F_0\). With
\(l_x=\log(cx/e)\) this gives
\[
 \ph(x)-\Delta-b_{\F_0}
 \le\log|\F_0|
 \le H(T)+l_x\big(x-I(T;Y)/J\big)+\ex(x).
\]
Since \(H(T)\le\ell I(T;Y)/(3J)\), we obtain
\(H(T)=O(\Delta+\ell^2)\).
Take a largest leaf \(\C_0\), with \(r\) residual edges, and
write \(b_0=b_{\C_0}\). The no-alarm argument of Section~\ref{sel}
gives \(r=O(x)\). The reverse estimate follows from
\(\log F_c(r)\ge\ph(x)-\Delta-b_0\) by Stirling's formula, first
yielding \(r\ge x/2\). Thus
\begin{equation}\label{eq:sel2}
 b_0=O(\Delta+\ell^2),\qquad
 x-O(\Delta/\ell+\ell)\le r\le O(x).
\end{equation}
For every event \(E\) of positive probability under the leaf law,
if \(E\) forces \(s\) particular residual edges, then \eqref{spread}
immediately gives
\begin{equation}\label{eq:charge}
 s\le\frac{\log(1/\PP_{\C_0}(E))}{a\ell}.
\end{equation}
This inequality will control the cost of the entire revealed prefix.

\subsection{Information from a cycle}
At a node consider a set of vertices closed under every remaining possible
matching. Look for a nonempty set of \(k\le K\) disjoint edges on these
vertices with joint probability at least \(\tau^k\). If one exists, query
one of minimum size. Inequality \eqref{bit} still holds because its proof
uses only smaller subsets of the candidate. Otherwise we may learn several
edges from a single answer.

\begin{lem}\label{lem:joint}
If no such set exists and \(4K\le t\), let \(Z\) be a deterministic
function of the matching specifying \(s=s_Z\) true edges on these vertices,
with \(1\le s\le K\). Conditional on the node,
\begin{equation}\label{eq:cycleinfo}
 I(Z;Y)\ge J\E s-O_q(K^2/t+K^2\tau).
\end{equation}
\end{lem}
\begin{proof}
For each answer \(z\) with specified edges \(E_z\), write \(U_z=\prod_{e\in E_z}R(Y_e)\) on the \(s\)
specified edges. Its conditional mean logarithm is \(sJ\).
Given a matching \(m\), let \(H_z(m)\) count its internal edges among the
\(2s\) endpoints. In the independent model the path and cycle calculation in the proof of \eqref{trace} gives \(\E[U_z\mid M=m]\le q^{H_z(m)}\), including for matchings
not giving \(z\). In the histogram model the colours involved come from
\(v\le2s\) distinct left positions. Relative to independent draws of law
\(\pi\), the probability ratio for counts \(u_i\) is
\[
 \frac{\prod_i(t\pi_i)_{u_i}}{(t)_v\prod_i\pi_i^{u_i}}
 \le\frac{t^{2s}}{(t)_{2s}}=2^{O(K^2/t)}
\]
where \((b)_j\) denotes the falling factorial. Thus the same bound holds
with this additional factor. Before receiving the answer, expand
\(q^{H_z}=\prod_e(1+(q-1)\ind_{\{e\in M\}})\) over possible internal edges.
Nonzero monomials use at most \(s\) disjoint edges, so
\[
 \E q^{H_z}\le (1+(q-1)\tau)^{\binom{2s}{2}}.
\]
Comparison with the density \(U_z/\E U_z\) relative to the prior observation
law gives
\[ D(P_{Y\mid Z=z}\Vert P_Y)\ge sJ-\log\E U_z. \]
This density is positive almost surely given \(z\). Average over \(z\).
\end{proof}

\subsection{Counting cycles in successive length bands}
Fix any full reference \(P_0\) on the \(2r\) residual vertices.
Count only cycles on those vertices. Put \(C_1=1/a\) and
\(b_0=b_{\C_0}\). We have \(2C_1\zeta\le1/2\).
\begin{lem}\label{lem:cycles}
For every event \(\mathcal H\) determined by \(M\), of probability at least
\(2^{-v}\) under the uniform law on \(\C_0\), \(v\ge0\), we have
\begin{equation}\label{eq:tail}
 \E[C(M,P_0)\mid\mathcal H]\le
 96C_1\zeta(r-x)_+
 +28C_1\frac{\Delta+b_0+v+\ell}{\ell}+C_2x^{1-\zeta}.
\end{equation}
\end{lem}
\begin{proof}
Use the uniform law on the event in \(\C_0\) throughout. The constants
and the threshold for \(x\) are independent of \(v,\mathcal H,P_0\).
Set \(k_j=2^j\) for \(0\le j\le d\), where \(K=2^d\le x^\zeta<2K\).
Band \(j\) consists of the reference edges in cycles of length in
\((k_j/2,k_j]\). There is also a last band of lengths above \(K\).
Let \(n_i\) be the random band sizes including that last band. Write
\(S_j=\sum_{i\le j}n_i\) for short-band prefixes. The deterministic bound is
\begin{equation}\label{eq:cycleweight}
 C(M,P_0)\le 2\sum_{j=0}^d n_j/k_j+r/K .
\end{equation}

\paragraph{Revelation order.}
At stage \(j\) reveal just the set of reference edges in band \(j\), then
find all true edges in it, before revealing the next set. Both matchings
are closed on the vertices of any announced band. Put
\[
 s_0=\lceil x^{1-2\zeta}\rceil,\qquad
 \lambda=(1-3\zeta)\ell,\qquad d_u=\log(cu)-\lambda .
\]
When \(u\ge s_0\) reference edges remain in the current short band, use the
joint test of Lemma~\ref{lem:joint} with size cap \(K\), if available.
Ties, contraction order and pivots are fixed deterministically.
A negative answer excludes just the joint event. On a positive answer
contract the verified edges successively. To contract \(ij\), remove \(i,j\)
and join their reference partners if \(ij\) was not itself a reference edge.
A double edge simply disappears. For each compatible matching the two reference neighbours
are on the same alternating cycle. The operation shortens that cycle and
preserves any bipartition. Only the reference edges are reconnected, so all
unremoved true edges are still original edges. The band keeps its original label.
If no test is available, expose and remove the entire current cycle of a
deterministically chosen reference edge. Its length is at most \(k_j\).
All branches terminate, since each negative answer strictly decreases the
set of possible matchings and each positive answer removes edges. Below
\(s_0\) reveal all remaining partners in order. In the last band use ordinary
partner queries throughout.

\paragraph{Global budget.}
For a step removing \(s\) edges allow \(\sum_{w=u-s+1}^u d_w\) in addition
to \(\lambda/J\) times the information of its answer. This sum is nonnegative
for \(u\ge s_0\), \(s\le K\) since \(s_0-K\ge x^{1-3\zeta}\) eventually.
A binary test (with \(s=0\) on failure) saves at least
\(\ell I(B';Y)/(3J)\) against this budget by \eqref{bit}, as
\(1-3\zeta-1/3\ge 1/3\).
For a whole cycle answer \(Z\), the length and first \(s-1\) successive partners
determine the cycle. Start at a prescribed endpoint and alternate true and reference edges.
The final partner is forced. Consequently
\begin{align*}
 H(Z)&\le\log K+(\E s-1)\log(cu)\\
 &\le(\lambda/J)I(Z;Y)+\E\sum_{w=u-s+1}^{u}d_w-\ell/2 .
\end{align*}
Indeed \(\log(cu)-\log K\ge(1-3\zeta)\ell\), replacing \(s\log(cu)\)
by the sum of logarithms costs \(O(K^2/s_0)\), and \eqref{eq:cycleinfo}
costs \(O(\ell(K^2/t+K^2\tau))=o(\ell)\). Indeed \(4K\le t\) eventually
as \(t\ge r\ge x/2\), and the powers \(4\zeta-1,2\zeta-1,2\zeta-a\)
are negative. These errors are absorbed at each node before summation.
Ordinary partner queries at or above the cutoff occur only in the last
band. Their total excess is \(O(\lambda\sum_{u=s_0}^r1/u)=O(\ell^2)\)
by \eqref{eq:basic}, since \(D=u\) or \(2u-1\) and
\(\lambda_0\le\lambda\le\log D-L_0\) eventually. Below the cutoff,
\(H(V)\le\log(cu)=d_u+\lambda\), so the total excess is at most
\(\lambda s_0\) per band, even for negative \(d_u\).

The sum of conditional entropies for the band announcements is at most the
entropy of their full vector, by dropping intervening conditioning. There are
at most \((r+1)^{d+2}\) size vectors. Given the sizes, the assignment of the
reference edges has at most \(r!/\prod_i n_i!\) possibilities. Thus the
announcement cost is at most \(O(\ell^2)+\E\log(r!/\prod_i n_i!)\).
Each removal charges the indices it passes, exactly once along every path.
The multinomial term in the upper bound therefore cancels by the identity
\begin{equation}\label{eq:cancel}
 \log\frac{r!}{\prod_i n_i!}+\sum_i\sum_{u=1}^{n_i}d_u
       =\log(r!)+r\log c-\lambda r .
\end{equation}
The information budget may include the announcements at no penalty since \(\lambda>0\).

For each short band, let \(I_j\) be the sum of the information of its binary
tests weighted by node probabilities, \(z_j\) the expected number of whole-cycle
answers, and \(H_j\) the sum of conditional entropies of all its answers
\emph{excluding} the announcement. The transcript determines \(M\).
Its information is at most \(Jx\) by \eqref{center}, since the original
centre works on the event. Write \(U=\sum_{j=0}^d(I_j/J+z_j)\).
There are \(O(\ell)\) bands. Summing and applying Stirling's formula gives
\[
 \ph(x)-\Delta-b_0-v\le H(M)
 \le\ph(r)+\lambda(x-r)-\tfrac13\ell U+O(s_0\ell^2).
\]
For \(w\) between \(r\) and \(x\),
\(\ph'(w)-\lambda=3\zeta\ell+\log(cw/x)\in(0,4\zeta\ell]\)
eventually, since \(x/2\le r=O(x)\). Integrating with the appropriate sign,
and bounding the answer entropies in each band separately, yields
\begin{align}
 U&\le 3(\Delta+b_0+v)/\ell+12\zeta(r-x)_++O(s_0\ell),
       \label{eq:savings}\\
 H_j&\le \ell\big(I_j/(3J)+2k_jz_j+2s_0\big).\label{eq:bandentropy}
\end{align}
Indeed \(\log(cu)\le2\ell\) eventually, so each cycle description costs
at most \(2k_j\ell\) and the last partners at most \(2s_0\ell\).
Use \eqref{bit} for the binary answers.

\paragraph{The cost of a prefix.}
Let \(T_j\) be the complete transcript through band \(j\) and \(\sigma_{\le j}\)
its announcements. A value of \(T_j\) of probability \(w>0\) determines
\(S_j\) distinct original true edges. Its probability in \(\C_0\) is at least \(2^{-v}w\). By
\eqref{eq:charge}, \(S_j\le C_1(v+\log(1/w))/\ell\). Average and
use \(\Delta+b_0+\ell\ge0\) to obtain
\begin{equation}\label{eq:prefix}
 \E S_j\le\frac{C_1}{\ell}\left(\Delta+b_0+v+\ell+
 H(\sigma_{\le j})+\sum_{i\le j}H_i\right).
\end{equation}
In detail, if \(\sigma_i\) is the announcement in band \(i\) and \(T_{-1}\)
is empty, then
\[
 H(T_j)=\sum_{i=0}^j\big[H(\sigma_i\mid T_{i-1})+H_i\big]
 \le H(\sigma_{\le j})+\sum_{i=0}^j H_i.
\]
Only the earlier answers are dropped from the conditioning of each announcement.

Given \(S_j=s\), there are at most \(\binom rs(j+1)^s\) prefix assignments.
For \(s>0\),
\[
 s\log(er(j+1)/s)
 \le 2\zeta\ell s+L_0 r(j+1)x^{-2\zeta}
\]
by maximising the difference, and the bound extends to zero. Consequently
\(H(\sigma_{\le j})\le 2\zeta\ell\,\E S_j+O(\ell+s_0\ell)\).
Absorb the first term in \eqref{eq:prefix} using \(2C_1\zeta\le1/2\).
Set \(D_v=\Delta+b_0+v+\ell\). To sum the resulting bounds take
\(\gamma_j=1/k_j-1/k_{j+1}\) for \(j<d\), and \(\gamma_d=1/K\).
Then \(\sum_{j=i}^d\gamma_j=1/k_i\), also when \(d=0\). Thus
\begin{align*}
 \sum_{j=0}^d\frac{\E n_j}{k_j}
  &=\sum_{j=0}^d\gamma_j\E S_j
   \le 2C_1\left(\frac{D_v}{\ell}+\sum_{i=0}^d\frac{H_i}{k_i\ell}\right)
              +O(s_0)\\
  &\le 2C_1\left(\frac{D_v}{\ell}+2U\right)+O(s_0),
\end{align*}
by \eqref{eq:bandentropy} and \(\sum_i1/k_i\le2\). In particular no factor
counting the bands multiplies \(U\). By \eqref{eq:cycleweight} and
\eqref{eq:savings},
\begin{align*}
 \E C(M,P_0)&\le 4C_1D_v/\ell+8C_1U+O(s_0+r/K)\\
 &\le 96C_1\zeta(r-x)_++28C_1D_v/\ell+O(s_0\ell+r/K).
\end{align*}
For fixed \(\zeta>0\), \(s_0\ell=o(x^{1-\zeta})\) and
\(r/K\le 2r x^{-\zeta}=O(x^{1-\zeta})\). This proves \eqref{eq:tail},
with \(C_2\) depending only on \(q,\beta_0\) once the starting threshold
is allowed to depend on \(\zeta,C\).
\end{proof}

\subsection{Recovering the size of the class}
\begin{proof}[Proof of Proposition~\ref{prop:localise}]
Let \(B_0\) be the right side of \eqref{eq:tail} at \(v=0\).
For a fixed full reference \(P_0\), Lemma~\ref{lem:cycles} implies
\[
 \PP_{\C_0}\{C(M,P_0)>B_0+28 C_1v/\ell\}\le2^{-v}.
\]
Indeed an event of larger probability would violate the conditional
expectation bound. Sum over integer steps \(v\ge0\). With
\(z=q^{28C_1/\ell}\le3/2\) eventually,
\(\E_{\C_0}q^{C(M,P_0)-B_0}\le1+\sum_{i\ge0}2^{-i}z^{i+1}\le7\).
For each \(m\in\C_0\) take its residual edges as reference and apply
the full-reference comparison at the end of Proposition~\ref{coarse}
directly to the current mixture. The histogram factor is \(2^{O_q(\ell)}\)
by the same argument because \(x/2\le r=O(x)\). We obtain
\[
 Jx\ge g_{\C_0}\ge rJ-B_0L_q-O_q(\ell).
\]
As \(96C_1\zeta L_q/J_0=1/4\), we may absorb the term in \((r-x)_+\).
By \eqref{eq:sel2},
\begin{equation}\label{eq:rim}
 |r-x|=O(\Delta/\ell+x^{1-\zeta}).
\end{equation}

It remains to reduce the cost \(b_0\). Put \(u=\Delta/\ell+\ell\).
From \eqref{eq:linear} with \(z=x\) and \eqref{eq:sel2},
\[
 0\le Jx-g_{\C_0}\le J(\Delta+b_0+\ex(x))/l_x=O(u).
\]
Every member of \(\C_0\) belongs to \(\F_0\), so by \eqref{center},
\(D(\mix{\C_0}\Vert\mix{\F})\le Jx+1-g_{\C_0}\le C_3u\)
for some constant \(C_3\). The event of no alarm on the \(t-r\)
removed edges has probability one under \(\mix{\C_0}\). Its probability
under \(\mix{\F}\) is therefore at least \(2^{-C_3u}\).
By \eqref{alarm}, the members of \(\F\) missing at most
\(\lceil(C_3u+1)/\kappa\rceil\) of the removed edges form a subfamily
\(\mathcal D\) of relative size at least \(2^{-C_3u-1}\).

Work under the uniform law on \(\mathcal D\). Let \(S\) be the vector of
absence indicators of these \(t-r\) edges and \(|S|\) its weight.
Conditional on previous indicators, if the next absence probability is
\(w\), its alarm supplies at least
\(h(\xi w)-w h(\xi)\ge\beta_0 h(w)-w\) bits by concavity of binary
entropy. Here \(\xi\) is the false-edge alarm probability (either \(\beta\) or \(t\beta/(t-1)\)) from
Section~\ref{sel}, unchanged for each matching missing that edge.
The chain rule gives
\[
 \beta_0 H(S)\le I(S;Y)+\E|S|.
\]
Applying \eqref{eq:linear} to each fibre of \(S\) gives
\[
 \ph(x)-\Delta-O(u)-H(S)\le H(M\mid S)
 \le l_x\big(x-I(S;Y)/J\big)+\ex(x).
\]
It follows that \(I(S;Y)\le O(u)+O(H(S)/\ell)\). As \(\E|S|=O(u)\)
we can absorb the last term and conclude \(H(S)=O(u)\).
Choose a fibre \(\B\) of relative mass at least \(2^{-H(S)}\)
in \(\mathcal D\), prescribing just the removed edges present there.
Thus \(b_\B=O(u)\) and \(r\le n\le r+O(u)\).
Together with \eqref{eq:rim} this proves \eqref{eq:strong}.
\end{proof}

\section{Conditional increments on random submatrices}\label{sec:matrix}
The goal is to control the average change of a Lipschitz function in a
single step with the leading constant in Pinsker's inequality. An individual
switch has cost up to two. Subtracting row and column potentials on
a random sample will reduce the relevant oscillation to \(1+o(1)\).
In a free problem of size \(s\) let \(U\) denote uniform measure on matchings.
For a real function \(F\) with Lipschitz constant one for \(\dd\), define
\(h_e=\E_U[F\mid e\in M]-\E_U F\). To force a given edge \(e=ij\), leave
it in place if present. Otherwise replace the two edges meeting \(i,j\) by
\(ij\) and the edge joining their previous partners. Denote the map by \(T_e\).
After any disjoint prescriptions leaving \(u\) free edges, every completion
containing \(e\) has \(u\) preimages in the bipartite case and \(2u-1\)
otherwise. There is one unchanged preimage and each other edge can be used
to undo the switch in one or two ways. Hence
\begin{equation}\label{eq:switch}
 g_e=F\circ T_e-F,\qquad |g_e|\le2,\qquad \E_U g_e=h_e.
\end{equation}
The conditional mean of \(g_e\) given disjoint prescribed edges is exactly
the increment of the free conditional expectation when \(e\) is imposed.

\begin{lem}[Random prescriptions]\label{lem:random}
Let \(A\) be a uniformly sampled set of \(j\) edges of \(M\sim U\),
\(1\le j\le\log s\). For any real \(g\) on matchings,
\begin{equation}\label{eq:var}
 \operatorname{Var}(\E[g(M)\mid A])\le
 O(j^2/s)\operatorname{Var}(g(M)).
\end{equation}
\end{lem}
\begin{proof}
Put \(H(A)=\E[g(M)\mid A]-\E g(M)\), \(V=\E H^2\).
Order the edges of \(M\) uniformly at random and group them into
\(b=\lfloor s/j\rfloor\) blocks \(A_i\) of size \(j\), ignoring the rest.
Two distinct blocks have the law of independent copies \(A,A'\) conditional
on disjoint vertex sets. This follows by counting completions of their union.
The probability \(p_0\) of intersection for independent copies is
\(O(j^2/s)\) by a union bound. Under either intersection or disjointness
both marginals remain unchanged, by transitivity on partial matchings.
Thus, using independence before conditioning and Cauchy--Schwarz on the
intersection event,
\[
 |\E H(A_i)H(A_{i'})|\le\frac{p_0}{1-p_0}V\qquad (i\ne i').
\]
With \(\overline H=b^{-1}\sum_iH(A_i)\) we have
\[
 V^2=\big(\E[(g(M)-\E g(M))\overline H]\big)^2
 \le\operatorname{Var}(g(M))\big(1/b+p_0/(1-p_0)\big)V .
\]
This proves the assertion, including \(V=0\). The estimate is asymptotic,
so we may take \(2j\le s\).
\end{proof}

For the next estimates suppose \(0<\omega=o(1)\) with
\(\log(1/\omega)=o(\ell)\). We do not need the upper bound \(1/\ell\)
here. Take \(m=\lfloor x\omega^2\rfloor\), \(m<s\le 2x\), and
\(k=\lfloor\sqrt{\ell}\rfloor\). In particular \(\log s\sim\ell\).
Sample \(k\) ordered rows and \(k\) ordered columns uniformly without
replacement in the two parts, independently in the bipartite case. In the
unrestricted case use a uniform ordered list of \(2k\) distinct vertices,
the first \(k\) as rows and the rest as columns. Write \(h_{ij}\) for the
increment on the corresponding edge.

\begin{lem}[Potentials on a sample]\label{lem:pot}
Except on an event of probability \(O(s^{-1/3})\) there are row and column
potentials \(a_i,b_j\), bounded in absolute value by a numerical constant,
such that simultaneously
\begin{equation}\label{eq:osc}
 0\le h_{ij}-a_i-b_j\le L,\qquad L=1+2s^{-1/4}.
\end{equation}
\end{lem}
\begin{proof}
Fix a bijection of the sampled positions and an order of its edges. Given
the next edge \(e\), its \(j\) predecessors form a uniform partial matching
avoiding the endpoints of \(e\), by symmetry. For \(j=0\) the increment
is exact. Otherwise this is the law of \(A\) in Lemma~\ref{lem:random}
conditioned to avoid those two vertices, an event of probability
\(1-O(j/s)\). Under \(U\), conditional on selecting a particular \(A\),
the completion is uniform. By \eqref{eq:switch} and \eqref{eq:var},
\[
 \PP\big\{|\E_U[g_e\mid A]-h_e|>s^{-1/4}\ \big|\ A
       \text{ avoids }e\big\}=O(k^2s^{-1/2}).
\]
Here the extra conditioning is on the sampling of \(A\), so the centre
remains \(h_e\). There are at most \(k(k!)^2=s^{o(1)}\) steps over
\emph{all} bijections and orders. Their simultaneous success has the claimed
probability.

Compare two bijections whose difference is a cycle on \(d\) rows. Reveal
the common edges first. The final conditional expectations differ by at
most \(d\), by using the same outside completion. Common increments cancel,
so the alternating sum of the \(h_{ij}\) on this cycle has absolute value
at most \(dL\). Every simple alternating cycle can be completed in this way.

The inequalities \(h_{ij}-L\le a_i-(-b_j)\le h_{ij}\) give directed arcs
of weight \(h_{ij}\) from column to row and \(L-h_{ij}\) in reverse.
The cycle bounds exclude every negative simple cycle, including the two-arc
case. Add a source with zero-weight edges to every vertex. Shortest path
distances supply \(a_i,-b_j\). After normalising \(a_1=0\), \(|h_{ij}|\le2\)
bounds all \(b_j\), then all \(a_i\).
\end{proof}

\subsection{An averaged one-step inequality}
Let the matching now have any law on the \(s\) free edges. Select a uniform
vertex independently, on the left when applicable, and take its partner.
Denote the oriented edge law by \(P\) and its free analogue by \(U_1\).
Each of the two marginals agrees with that of \(U_1\). In the unrestricted
case the diagonal is absent. Write \(D=s\) or \(2s-1\), \(\phi=dP/dU_1\),
and
\[
 K_f=\E_{U_1}\psi(\phi),\qquad
 K_d=\E_{U_1}[\psi(\phi)\ind_{\{\phi\le\sqrt D\}}].
\]
These are the row averages in Lemma~\ref{lem:local}, since on a row
\(\phi=Dp_i\).

\begin{prop}\label{prop:step}
Uniformly over these laws and functions \(F\), for \(B=\ell^{1/4}\),
\begin{equation}\label{eq:step}
 |\E_P h_e|\le(\cost+o(1))\sqrt{K_d}
    +O\left(K_d/\log B+K_f/\ell+s^{-1/4}\right).
\end{equation}
\end{prop}
\begin{proof}
Put \(A=\phi-1\), \(T=\E_{U_1}[\phi\ind_{\{\phi>B\}}]\).
For \(z>B\) large, \(\psi(z)\ge z\log z/2\). Splitting at \(\sqrt D\)
gives \(T=O(K_d/\log B+K_f/\ell)\).
Denote the sample average by brackets, and the sample row and column means
of \(A\) by \(\bar A_i,\bar A^j\). On the good event of Lemma~\ref{lem:pot},
subtract the potentials and the centre \(L/2\) of the residual interval.
Pointwise on that event,
\[
 |\langle Ah\rangle|\le \frac L2\langle |A|\rangle+
 C\left(k^{-1}\sum_i|\bar A_i|+k^{-1}\sum_j|\bar A^j|\right).
\]
The right side is nonnegative, so we may bound its expectation
\emph{without} conditioning on success. On the exceptional event use
\(|h|\le2\) and truncate at \(B\), at expected cost \(O(Bs^{-1/3}+T)\).
Each sampled cell has distribution \(U_1\) and \(\E_{U_1}h_e=0\).

Conditional on just one row vertex, its columns are a uniform sample without
replacement from all its candidates, also in the unrestricted case.
The population mean of \(A\) is zero. Truncate to
\(A'=A\ind_{\{\phi\le B\}}\). The omitted values and the change of population
mean cost at most \(2T\) on average. For the centred truncated sample the
mean absolute error, averaged over the row vertex, is at most
\[
 \sqrt{\E_{U_1}(A')^2/k}\le\sqrt{2B K_d/(L_0 k)}.
\]
Use the finite population variance bound and
\((z-1)^2\le2B\psi(z)/L_0\) on \([0,B]\) by the second derivative.
The column argument is identical. Crucially, no independence between the
potentials and the sampled entries was used. We have now bounded the left
side of \eqref{eq:step} by
\[
 L\|P-U_1\|_{\TV}+O(\sqrt{B K_d/k}+Bs^{-1/3}+T).
\]

Set the density to one wherever it exceeds \(\sqrt D\). Redistribute the
removed mass to cells below one, never exceeding one. This is possible
because the total deficit equals the total excess. The resulting law has
divergence at most \(K_d\) since all changed densities move towards one.
Its total variation distance from \(P\) is at most \(T\). Pinsker's inequality
in bits yields
\[
 \|P-U_1\|_{\TV}\le\cost\sqrt{K_d}+T.
\]
Indeed project onto the set of positive excess and use the lower bound
\(4/\ln 2\) on the second derivative of binary divergence in its first
argument. The modified law need not preserve row or column marginals,
as the cancellation was performed before this modification.
Since \(B/k=o(1)\) and \(Bs^{-1/3}=O(s^{-1/4})\), the result follows.
\end{proof}

\section{From observation deficit to transport}\label{sec:trans}
\subsection{One coupling for the entire class}
\begin{prop}\label{prop:couple}
With \(\omega\) as in Section~\ref{sec:matrix}, suppose a radius family satisfies \(\log N\ge\ph(x)-D_0\) with
\(0\le D_0\le Cx\) for a fixed \(C\). Choose \(\B\) by \eqref{eq:strong}
and let \(A_0=D_0+x\omega\). For every fixed \(1\le p<\infty\),
\begin{equation}\label{eq:coupling}
 \W_p(P^\mathrm{mat}_\B,U_\B)^2
 \le \cost^2 xD_0+o(x A_0).
\end{equation}
The error is uniform throughout this range of \(D_0\).
\end{prop}
\begin{proof}
Fix \(b>p+1\) and a subset \(\A\subseteq\B\) with
\(|\A|\ge x^{-b}|\B|\). Use the same specified edges and the same \(n\)
for \(\A\), even if extra edges become common. Under its uniform law reveal
partners using uniform pivots down to \(m=\lfloor x\omega^2\rfloor\) as in
Section~\ref{sec:matrix}. We claim
\begin{equation}\label{eq:pairbudget}
 \sum_{s>m}\E K_{d,s}\le D_0+o(A_0),\qquad
 \sum_{s>m}\E K_{f,s}=O(A_0).
\end{equation}
Indeed \(g_\A\le Jx\), and the loss in log size relative to the radius
family is at most \(b_\B+b\ell=o(A_0)\) by \eqref{eq:strong}.
For \(\lambda=\log(cm/e)\), the derivative of \(\ph(u)-\lambda u\)
between \(n\) and \(x\) is \(O(1+\log(1/\omega))=o(\ell)\). Hence
\[
 |\ph(n)-\ph(x)+\lambda(x-n)|
  =O\big((1+\log(1/\omega))(D_0/\ell+x^{1-\zeta})\big)=o(A_0).
\]
Also \(\ex(m)+\lambda\sqrt n+\log(n/m)=o(x\omega)\).
Use \eqref{eq:globald}. For the second estimate, \eqref{eq:globalf} and
Stirling give \(O(D_0+\ell x^{1-\zeta}+\ell)=O(A_0)\).
Here \(x^{-\zeta}\ell^a=o(\omega)\) for every fixed \(a\).
The derivative estimate explains the restriction on the scale. For
\(\omega=x^{-\gamma}\) with fixed \(0<\gamma<1/2\), the derivative
would have order \(\ell\) and the loss could have order \(D_0\).

For a 1-Lipschitz \(F\) let \(f_s\) be its free completion mean after a
prefix leaving \(s\) edges. Given the history \(\mathcal H_s\) just before
the next pivot, the edge law \(P\) of Section~\ref{sec:matrix} gives
\[
 f_n=\E_{U_\B}F,\qquad
 \E_{\A}[f_{s-1}-f_s\mid\mathcal H_s]=\E_P h_e .
\]
This identity uses the free conditional means on the observed prefix, even
though the prefix itself is sampled from \(\A\). Since the remaining diameter
is at most \(m\), telescoping and \eqref{eq:step} give
\begin{equation}\label{eq:meanF}
 |\E_{\A}F-\E_{U_\B}F|\le
 \cost\sqrt{xD_0}+o(\sqrt{x A_0}).
\end{equation}
For the leading term use Cauchy--Schwarz on the histories and steps, giving
\((\cost+o(1))\sqrt{n(D_0+o(A_0))}\), with a nonnegative upper error.
The remaining terms are
\(O(A_0/\log B+A_0/\ell+xm^{-1/4}+m)=o(\sqrt{x A_0})\).
In particular no division by \(D_0\) has occurred.

Apply \eqref{eq:meanF} to \(F=\dd(\,\cdot\,,\A)\). Its mean on \(\A\)
is zero. Under \(U_\B\) the martingale of its conditional means for successive
partners has increments bounded by two by \eqref{eq:switch}. A common
nonnegative upper bound in \eqref{eq:meanF}, increased by
\(\sqrt{8(b+1)n\ln x}\), gives a radius \(R_0\) for which
\(U_\B(\A^{R_0})\ge1-x^{-b-1}\), by the Azuma--Hoeffding inequality.
Here \(\A^{R_0}\) is the closed neighbourhood. For \emph{every}
\(\A\subseteq\B\) we therefore have
\[
 U_\B(\A^{R_0})\ge|\A|/|\B|-x^{-b},
\]
using just nonnegativity for smaller subsets. We do not take a union bound
over the subsets.

Place the class law on source capacities and the free law on sink capacities
in a bipartite flow network. Join pairs at distance at most \(R_0\) with
capacity two. A minimum cut has capacity at most one, so it contains every
neighbour of its source-side left set on the source side. The last display
bounds its capacity below by \(1-x^{-b}\). By max-flow min-cut, complete the
remaining mass of at most \(x^{-b}\) arbitrarily to a coupling. Its distance
has \(L^p\) norm at most \(R_0+nx^{-b/p}\), proving \eqref{eq:coupling}.
\end{proof}

\subsection{Covering under the two constraints}
\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:stab}]
Take \(\omega\) as in \eqref{eq:rho}. For a radius family use Proposition~\ref{prop:couple} on each successive
remainder of size at least \(N2^{-x\omega}\), always at the same centre,
with \(D_0=\Delta+x\omega=x\varrho\). Remove the selected class and repeat.
Each class has size at least \(N2^{-O(x/\ell)}\) and satisfies
\(|n-x|=o(x/\ell)\) by \eqref{eq:strong}. This gives the claimed number
of classes, discarded fraction and maximum distance.

For a mean family define \(Y_0=D(P_M\Vert\mix{\F})/J\), so \(\E Y_0=x\).
Theorem~\ref{main} applied at centre \(\mix{\F}\) gives, for \(0\le u\le x/2\),
\[
 \PP(Y_0\le x-u)\le
 \min\{1,2^{\Delta+O(\ell^2)-u\log(cx/2)}\}.
\]
Beyond \(x/2\) use the value there. Integration up to \(x\) yields
\begin{equation}\label{eq:tails}
 \E(Y_0-x)_+=\E(x-Y_0)_+=O(\varrho x/\ell).
\end{equation}
Discard values above \(x+x/\ell\), of mass \(O(\varrho)\), and below
\(x-4\varrho x/\ell\), of mass \(2^{-\Omega(\varrho x)}\).
Group the rest by \(y=\lceil Y_0\rceil\).
In each group extract classes while its remainder has at least \(N/x^6\)
members. This discards at most \(O(x^{-5})\) additional mass in all.
The radius parameter is now \(y\). Use
\[
 d_y=\ph(y)-\log N+6\ell,\qquad D_y=(d_y)_+ .
\]
For every group used, \(D_y=O(x)\), and \(d_y\ge-O(\ell^2)\) by
Theorem~\ref{main}. Thus the uniformity up to linear deficits in
Proposition~\ref{prop:couple} is important. By \eqref{eq:strong} each
class has size at least \(N2^{-O(x/\ell)}\) and \(n\le x+O(x/\ell)\).
Its size gives \(n\ge x-o(x/\ell)\) by Stirling since \(\Delta=o(x)\).

Write \(p_\B=|\B|/N\), indexing \(y\) by the group of \(\B\).
Taylor's formula at \(x\) gives
\begin{equation}\label{eq:tay}
 \sum_\B p_\B D_y\le\Delta+
 \log(cx)\sum_\B p_\B(y-x)+o(x\varrho)\le\Delta+o(x\varrho).
\end{equation}
In detail, \(\sum p_\B |y-x|\le1+O(\varrho x/\ell)\) by \eqref{eq:tails}.
The weighted quadratic remainder is bounded by
\(O(\max |y-x|/x)\sum p_\B|y-x|=o(x\varrho)\).
The negative parts of \(d_y\) and the \(6\ell\) term are negligible.
Rounding adds at most one before multiplication by \(\log(cx)\).
Omitting the positive tail decreases the linear term, and the total omitted
negative deviation is at most \(x(2^{-\Omega(\varrho x)}+O(x^{-5}))\).
This explains the second inequality for every admissible \(\omega\).

Since \(y/x\to1\) uniformly, the same \(\omega\) has
\(\log(1/\omega)=o(\log y)\). Thus \eqref{eq:coupling} at radius parameter
\(y\) with this common \(\omega\), divided by \(x^2\) and averaged
using \eqref{eq:tay},
proves \eqref{eq:rms}. Finally discard classes with \(v_\B>A\varrho^{1/3}\).
Their mass is at most \(\sum p_\B v_\B^2/(A^2\varrho^{2/3})\). Adding the initial
\(O(\varrho)\) proves \eqref{eq:trade}. Taking \(A^3=c_*^2\) equalises the bounds.
\end{proof}

\section{Sharpness of the transport bounds}\label{sec:sharp}

We use the same bias parameter in both geometries. In a block with \(u\)
edges, \(u\) even, split each part into two equal halves in the bipartite case,
or split the \(2u\) vertices into two sets of size \(u\) otherwise. Count by
\(T\) the edges staying in corresponding halves, or within either half,
respectively. Since one edge contributes either zero or one,
\(|T(M)-T(M')|\le\dd(M,M')\). Put
\[
 a_0=2/\ln2=1/c_*^2,\qquad
 k_u=\lfloor u/4+\theta u/2\rfloor,\qquad j_u=u-2k_u ,
\]
where \(\theta>0\) tends to zero. The layer \(T=2k_u\) has size
\begin{equation}\label{eq:layers}
 H_1(u)=u!\frac{\binom{u/2}{k_u}^2}{\binom u{u/2}},\qquad
 H_2(u)=\binom{u}{j_u}^{\!2}j_u!
 \left(\frac{(u-j_u)!}{2^{(u-j_u)/2}((u-j_u)/2)!}\right)^2 .
\end{equation}
For a permutation choose the image of the first half. For an unrestricted
matching choose the crossing endpoints, their bijection and both internal
matchings. Stirling's formula and the Taylor expansion of binary entropy give
\begin{equation}\label{eq:layerlog}
 \log H_c(u)=\ph(u)-a_0\theta^2u+O(\theta^4u+\log u).
\end{equation}
Indeed the loss from the full logarithmic count is
\(u[1-h(2k_u/u)]+O(\log u)\) in both cases.

\subsection{The radius lower bound}
Use the largest even \(u\le t\), the entire layer, and at most one fixed edge.
For independent pairs the centre is the product of the vertex marginals on
the layer block, with the true law on the possible fixed edge. For a histogram
choose the left word by the prescribed law, copy the fixed position, if any,
and generate the remaining right colours independently with law \(\pi\).
The divergence of every member is \(uJ\), including in the histogram case
by averaging the negative log probabilities of the copied colours.
Thus \(x=u\). Take \(\theta^2\log u\to\infty\), giving
\(\varrho\sim a_0\theta^2\). Each class with \(n=x+O(x/\ell)\) fixes
\(O(u/\log u)\) edges. Under free completion its mean \(T\) is
\(u/2+O(u/\log u)\). Indeed the remaining possible internal edges each have
probability \(1/n\) or \(1/(2n-1)\), and each half loses only \(O(u/\log u)\)
vertices. In the class \(T=u/2+\theta u+O(1)\). Even the mean distance in
any coupling divided by \(x\) is at least \((1-o(1))\theta\). This proves
necessity for every retained class and all fixed \(p\).

\subsection{Information inside a restricted layer}
In the construction below only one block varies at a time. We need an
estimate that allows the colours in different blocks to be dependent, as
happens for prescribed histograms.

\begin{lem}\label{lem:types}
Suppose all edges outside a block of \(u\) edges are fixed. Within the block
take any subfamily of proportion at least \(u^{-C}\) of either the full
family or one layer in \eqref{eq:layers}. For the uniform prior on this
subfamily the information is \(uJ+O_{q,C}(\log u)\), uniformly in \(t\ge u\).
\end{lem}
\begin{proof}
For a group of \(d\) vertices of common marginal \(\nu'\), let \(N_a\)
be the colour counts and \(\widehat\nu_a=N_a/d\).
In our applications \(\operatorname{Var}N_a\le2d\nu'_a\). Indeed, given
a matching in the independent model, the contributions of different edges are independent. Each is a variable \(Z\) in \(\{0,1,2\}\) with \(Z^2\le2Z\), and the sum's conditional
mean is constant. In the histogram model a group of right coordinates
has hypergeometric counts. The uniform lower bound for expected log type sizes
in Section~\ref{count} now gives
\begin{equation}\label{eq:type}
 \E\log(d!/\textstyle\prod_a N_a!)\ge dH(\nu')-O_q(\log(d+1)).
\end{equation}

Write \(Q'\) for the observation law before restriction and \(P'\) for the
restricted law, on the variables used below. Data processing gives
\(D(P'\Vert Q')\le C\log u\). For independent pairs retain just the block.
Its unrestricted reference law \(Q'\) is invariant under permutations within
each part and half separately, using just the halves in the general geometry.
For a full family one may use the whole block or the two parts. Thus each word has
probability at most the reciprocal of the product of its group type sizes.
By \eqref{eq:type} the cross entropy \(\E_{P'}[-\log Q']\) is at least the sum
of the vertex entropies minus \(O_q(\log u)\). Subtract \(D(P'\Vert Q')\)
and then \(uH(W)\) to obtain the information lower bound. The fixed edges
contribute no information.

For histograms retain the full left word \(X\) and the variable right word
\(Y'\). Conditional on \(X\), the reference law is invariant under permutations
within the right halves. The left marginal is unchanged. Therefore
\[
 H_{P'}(Y'\mid X)\ge
 \sum_i\E_{P'}\log\big(d_i!/\textstyle\prod_a N_{i,a}!\big)-C\log u
 \ge uH(\pi)-O_{q,C}(\log u),
\]
where \eqref{eq:type} is applied unconditionally to the right counts.
All other outputs are determined given \(X\), and \(Y'\) is determined given
\(X\) and the matching. The upper bound \(uJ\) follows in both models as
for residual fibres in Section~\ref{sec:count}.
\end{proof}

\subsection{A rare component and the full trade-off}
Let \(m\) be the largest even integer at most \(t/3\), \(L=\log m\), and
take \(0<\gamma\le 1/2\) with \(\theta\to0\) and
\(\gamma\theta^2 L\to\infty\).
Let \(b\) be the first even \(u\ge m\) with \(H_c(u)\ge2 F_c(m)\), keeping
\(\theta\) fixed in this search. Then
\begin{equation}\label{eq:bsize}
 b-m=(a_0+o(1))\theta^2m/L,\qquad 2 F_c(m)\le H_c(b)\le O(b^2)F_c(m).
\end{equation}
Indeed, for \(u-m=O(\theta^2m/L)\), \eqref{eq:layerlog} gives uniformly
\[
 \log(H_c(u)/F_c(m))=(u-m)L-a_0\theta^2m+o(\theta^2m).
\]
This excludes all indices below the threshold with coefficient \(a_0-\epsilon\)
and ensures one by \(a_0+\epsilon\), for each fixed \(\epsilon>0\).
The ratio \(H_c(b)/H_c(b-2)\) is \(O(b^2)\).
For \(c=1\), \(k_u\) increases by zero or one and the numerator binomial
ratio is bounded. For \(c=2\), write \(H_2(u)=(u!)^2/(j_u!2^{2k_u}(k_u!)^2)\).
Exactly one of \(j_u,k_u\) increases, by two or one respectively, so the
factorial quotient in the denominator grows by order \(u^2\).

Use disjoint blocks of \(m,b\) edges and fix all remaining edges. Choose one
reference matching in each block. The main component \(\mathcal U\) fixes
the second block at its reference, allowing all matchings on the first with
at most four reference edges. The rare component \(\mathcal V\) fixes the
first block and uses a subset of the layer in the second, again keeping
at most four reference edges. The expected number of coincidences is at
most one in the first full block and at most two in the second layer.
In the layer a specified edge has probability at most \(2/b\) in the
bipartite case and at most \(1/(b-1)\) otherwise, by the within-half symmetries.
Thus at least \(4/5\) and \(3/5\) of the respective choices survive.
By \eqref{eq:bsize} we can choose
\[
 |\mathcal V|=\lfloor\gamma|\mathcal U|/(1-\gamma)\rfloor .
\]
This is at least an inverse polynomial fraction of the layer, since
\(1/\gamma=O(L)\). The components are disjoint, the actual rare weight is
\(\gamma'=\gamma+O(1/F_c(m))\), and \(\log N=\ph(m)+O(L)\).
By Lemma~\ref{lem:types} and the chain rule, with at most one bit from the component label, we obtain
\begin{equation}\label{eq:rare}
 x=m+\gamma(b-m)+O(L),\qquad
 \varrho=(a_0+o(1))\gamma\theta^2.
\end{equation}
For the latter use \(\ph'(m)=\log(cm)\), \eqref{eq:bsize}, and
\(\gamma\theta^2 L\to\infty\).

Any class in the relaxed window \(n=x+O(x/\ell)=m+O(m/L)\) is pure.
Indeed two members of different components share at most
\(t-m-b+8<t-n\) edges. In a rare class suppose \(s\) edges are specified
in the second block. Then \(d=n-b+s\) free edges outside it are deterministic
in the class. If \(s>2\theta m\), a free completion misses on average
\(d(1-1/D_n)\) of these edges, where \(D_n=n\) or \(2n-1\).
Otherwise count \(T\) within the second block. In the bipartite case, writing
\(a_i,b_i\) for the prescribed left and right endpoint counts in halves \(i=1,2\),
with \(\sum a_i=\sum b_i=s\), its free mean is at most
\[
 s+\frac{\sum_i(b/2-a_i)(b/2-b_i)}{n}
 \le b^2/(2n)+s(1-b/n)+s^2/n .
\]
In the general case, with \(a_1+a_2=2s\), it is at most
\[
 s+\frac{\binom{b-a_1}{2}+\binom{b-a_2}{2}}{2n-1}.
\]
Both bounds are at most \(b/2+O(m/L+s^2/m)=b/2+o(\theta m)\), while
\(T=2k_b\) in the class. Thus in either case, even for a singleton rare class,
\begin{equation}\label{eq:rarecost}
 v_\B\ge\W_1(P^\mathrm{mat}_\B,U_\B)/x\ge(1-o(1))\theta .
\end{equation}

If \(\alpha=O(\varrho)\), the remaining rare mass is \((1-o(1))\gamma\).
The weighted square cost is at least \((1-o(1))\gamma\theta^2\sim c_*^2\varrho\).
For \eqref{eq:trade}, fix \(A'>A>0\), take
\(\theta=L^{-1/4}\) and \(\gamma=\theta/(a_0(A')^3)\).
By \eqref{eq:rare}, \(\theta/\varrho^{1/3}\to A'\).
Even a threshold \((A+o(1))\varrho^{1/3}\) forces removal of the entire rare
component, and \(\gamma'/\varrho^{1/3}\to c_*^2/(A')^2\). Let \(A'\downarrow A\)
after taking the asymptotic limit. The balanced example \(\gamma=\theta=L^{-1/4}\)
gives the common coefficient \(c_*^{2/3}\). This proves sharpness for every
fixed allowed channel and for prescribed histogram sequences.

\subsection{The full family admitted by a list}
For the transversal problem take \(W(0,1)=W(1,0)=1/2\), so \(J=1\).
If a list \(\LL\) of at most \(2^{t+b}\) sets admits \(N\ge1\) matchings,
its uniform law is a centre of radius at most \(b\). Thus
\(\log N\le\Phi_2(b)+\tfrac12(\log b)^2+O(\log b)\) uniformly in \(t\), and the radius
part of Theorem~\ref{th:stab} applies with \(x=b\).

For sharpness let \(t\) be even and split the vertices into two sets
\(A,A^c\) of size \(t\). Let \(k\) be the largest even integer at most
\(t/2-\theta t\), where \(\theta>0\), \(\theta\to0\) and
\(\theta^2\log t\to\infty\). Set
\[
 \LL=\{I:|I|=t,\ \big|2|I\cap A|-t\big|\le k\},\qquad b=\log|\LL|-t.
\]
Since all balanced sets belong to the list, \(b=t+O(\log t)\).
With \(j\) crossing edges, the number selected in \(A\) runs from
\((t-j)/2\) to \((t+j)/2\). Thus the admitted matchings are exactly those
with \(j\le k\). For even \(j\), let \(N_j\) be the expression for \(H_2(t)\)
in \eqref{eq:layers} with \(j_t\) replaced by \(j\). Uniformly in \(j\),
\(\log N_j=\Phi_2(t)-t[1-h(j/t)]+O(\log t)\).
Summing up to \(k\) and using monotonicity of \(h\) below \(1/2\) gives
\[
 \log N=\Phi_2(b)-(a_0+o(1))\theta^2t,\qquad
 \varrho\sim a_0\theta^2 .
\]
Under free completion in any allowed class, the expected crossing count is
\(t/2+O(t/\log t)\), whereas in the class it is at most \(k\).
This gives \(v_\B\ge(1-o(1))\theta\) and completes the proof of
Theorem~\ref{th:stab}.

\begin{prop}[Exact transport for two halves]\label{prop:layers}
For two laws invariant under separate permutations of \(A\) and \(A^c\),
their \(\W_p\) distance is the \(\W_p\) distance of their crossing counts
on the integers with the absolute distance. In particular, if \(U\) is
uniform on all matchings and \(U_k\) uniform on the admitted family, then
\[
 \W_1(U,U_k)=\frac{t^2}{2t-1}-
     \frac{\sum_{j\le k}jN_j}{\sum_{j\le k}N_j}.
\]
\end{prop}
\begin{proof}
Projection is 1-Lipschitz. Conditional on the count, either law is uniform
by transitivity. For two feasible counts \(j\ge i\), start uniformly at \(j\),
remove \(j-i\) uniformly chosen crossings, then independently and uniformly
pair the exposed endpoints within each half. The new matching is uniform at
\(i\) by invariance and is at distance \(j-i\). Reverse the coupling if needed
and lift any coupling of the counts. For the last formula conditioning downwards
gives stochastic domination, so a common quantile couples the counts with
mean distance equal to the difference of their means.
\end{proof}

\section{A sharper comparison and harmonic moments}\label{mom}
We return to the experiment of Section~\ref{colour} with its arbitrary
law \(\rho\) and log density parameter \(\Lambda=1+\log\norm f^2\).
The stability question now concerns edge probabilities when the
observable chi-squared divergence is close to its upper bound. Write
\(h_v=|\{i:v_i>0\}|\) for the number of colours actually present.
Throughout Sections~\ref{mom}--\ref{ext} put
\[
 \delta=n^{-a'},\qquad N=D_n\delta,\qquad L=\ln N .
\]
Thus \(N\) now denotes the ratio of the marginal cap to the uniform edge
probability. We use a natural logarithm in \(L\) to state the correction.

\begin{thm}\label{mixing}
Assume \eqref{prereq} with fixed parameters and \(Q\) fixed. Uniformly
over \(v\), as \(n\to\infty\),
\[
 \norm{L_v(f-1)}^2\le
 \frac{(ch_v-1)(\Lambda-1)\delta\ln2}{L-1}
 \left(1+o(1/L)\right).
\]
When \(ch_v=1\) the left side vanishes. The best leading coefficient
of \(\Lambda n^{-a'}/\log n\) over all types and admissible sequences is
\((cQ-1)/(1-a')\), already for \(\Lambda=O(\log n)\). In the full
polylogarithmic class one cannot replace \(L-1\) by \(L-1+\varepsilon\)
for any fixed \(\varepsilon>0\) while retaining the indicated relative precision.
\end{thm}
The proof has two parts. We first bound the contribution of levels above one,
then compare the squared marginal deviations to relative entropy.
Section~\ref{ext} gives the examples for sharpness.

\subsection{Moments of harmonic polynomials}
At any fixed degree \(d\), call coefficients \(u^{(d)}_S\) harmonic if
they satisfy the partner-sum condition in the proof of Lemma~\ref{levels}.
The coefficients of interest and the associated quantities are
\[
 u^{(d)}_S=\alpha_d(T_df_d)(S),\quad
 H_d=\sum_{|S|=d}(u^{(d)}_S)^2,\quad
 B_d^\infty=\max_{|S|=d}|u^{(d)}_S|,\quad
 Y_d(M)=\sum_{\substack{S\subset M\\|S|=d}}u^{(d)}_S .
\]
We use \(B_d^\infty\) to distinguish the maximum from the matrices \(B_l\)
of Section~\ref{samp}. In the bipartite case at \(d=2\) these sums are
double-indexed permutation statistics, as studied in \cite{ZX}.
Level inequalities under globalness conditions on the symmetric group
are proved in \cite{KL}. We give a direct moment argument for both spaces.

\begin{lem}\label{moment}
For arbitrary real harmonic coefficients, any fixed \(d\ge1\) and real
\(p\ge2\),
\[
 \|Y_d\|_{L^p(U)}\le C_d p^d\max\{B_d^\infty,\sqrt{H_d/n}\}.
\]
In particular, writing \(Y=Y_2\),
\begin{equation}\label{quad}
 \|Y\|_{L^p(U)}
 \le C p^2\max\{B_2^\infty,\sqrt{H_2/n}\}.
\end{equation}
\end{lem}
\begin{proof}
It suffices to round \(p\) up to the next even integer. For \(p>n\)
use \(|Y_d|\le\binom nd B_d^\infty\), so assume \(p\le n\).
Extend the coefficients to a tensor on \(2d\) endpoints by zero on
illegal tuples. For \(c=1\) orient edges from left to right, and for
\(c=2\) allow both orientations. The counting-measure Euclidean norm
is \(\sqrt{d!c^dH_d}\). The sum in each slot vanishes with all others
fixed, including when fixed endpoints conflict.

Write each factor as a sum over ordered \(d\)-tuples of distinct edges
divided by \(d!\). In the moment expansion partition the \(dp\) edge
slots by equality. Discard partitions identifying two slots of the same
factor. With \(l\) blocks labelled by first occurrence, we sum over
\(l\) disjoint edges. Terms with \(l>n\) vanish. Otherwise the exact
outside factor and a useful estimate are
\[
 (d!)^{-p}c^{-l}\alpha_l,\qquad
 \alpha_l\le1/(n)_l\le(e/n)^l.
\]
Each abstract edge is oriented only once. The geometric mean of the
largest \(l\) factors in \(n!\) is at least \((n!)^{1/n}\ge n/e\).

Remove distinctness of the \(2l\) endpoints by M\"obius inversion on
partitions, separately on each side for \(c=1\). A block of size \(z\)
contributes \((-1)^{z-1}(z-1)!\). For \(b\) blocks the sum of absolute
coefficients is at most the number of permutations of \(2l\) objects
having \(b\) cycles, by giving each block a cyclic order. Each block
now introduces a free variable. A repeated variable within a factor
makes it zero. A variable in just one factor annihilates the sum.
We may therefore suppose each variable occurs in at least two factors.

Keep \(s\le2\min(l,b)\) factors covering every variable at least twice.
If \(b\le l\), take the union of two choices per variable. If \(l<b\),
choose two factors using each repeated abstract edge and the unique factor
using each single edge. A variable coming from a repeated edge is already
covered twice. A variable arising only from single edges retains all its
occurrences.

Bound the other \(p-s\) factors by \(B_d^\infty\). The sum of the product
of the remaining absolute values is at most \((d!c^dH_d)^{s/2}\).
Indeed for a variable appearing in \(r\ge2\) factors, apply H\"older
with exponent \(r\) and use \(\|\cdot\|_{\ell^r}\le\|\cdot\|_{\ell^2}\)
for counting measure. This replaces each incident factor by its Euclidean
norm in the given variable. Keep its other slots and iterate. With
\(M_d=\max\{B_d^\infty,\sqrt{H_d/n}\}\), the bound for a term including
the outside factor but before the M\"obius multiplier is
\[
 C_d^p n^{-l+s/2}M_d^p\le C_d^p n^{-(l-b)_+}M_d^p .
\]
There are at most \(\binom{dp}l l^{dp-l}\) edge partitions, by choosing
a representative in each block. There are at most
\(\binom{2l}b(2l)^{2l-b}\) permutations with \(b\) cycles, by inserting
symbols in increasing order and choosing which start a cycle.
For fixed \(l,b\) the combined cost apart from \(C_d^p M_d^p\) is at most
\[
 p^{dp-l+2l-b} n^{-(l-b)_+}\le p^{dp}.
\]
Here \(p\le n\) absorbs the excess when \(l>b\).
The \(O_d(p^2)\) index pairs are absorbed in \(C_d^p\).
Take the \(p\)-th root.
\end{proof}

\subsection{Controlling the projected coefficients}
For \(d=2,3\) the coefficients in the first display defining \(Y_d\)
satisfy \(B_d^\infty=O(\delta^d)\). This requires a projection estimate.
For \(1\le i<d\), take \(h_i=T_i g_i\) with \(g_i\in W_i\) and
\(T_i^*h_i=f_i\) as in Lemma~\ref{levels}. On an \(i\)-edge sample,
conditioning the sum defining \(T_i^*h_i\) and grouping by the common
edges gives, by \eqref{harm},
\[
 \binom ni T_i f_i=R_n h_i,\qquad
 R_n=\sum_{l=0}^i d_l(n)B_l ,
\]
Here the operators are those at level \(i\). For fixed \(i\) the
\(\ell^\infty\)-operator norm of \(R_n-I\) is \(O_i(1/n)\) by row sums.
Thus \(\|h_i\|_\infty\le2\binom ni\|T_i f_i\|_\infty\) for large \(n\).
On a prescribed \(d\)-edge matching \(P\), for \(n\ge d+i\),
\[
 \binom ni T_d f_i(P)=
 \sum_{l=0}^i \frac{F_c(n-d-l)}{F_c(n-d)}
 \sum_{\substack{I\subset P\\|I|=i-l}}
 \ \sum_{\substack{|T|=l\\V(T)\subset V(P)\setminus V(I)}} h_i(I\cup T).
\]
Before cancellation the inner sum is over \(V(T)\) disjoint from \(V(P)\).
Excluding \(V(P)\setminus V(I)\) as in \eqref{harm}, only the positive
term putting all \(2l\) slots inside this set survives. Some vertices
may remain unused. The number of terms is now bounded in terms of \(d\),
so \(\|T_df_i\|_\infty\ll_d\|T_if_i\|_\infty\).
At level one \(\alpha_1T_1 f_1(e)=p_e-1/D_n\) has modulus at most
\(\delta\). The identity
\[
 u^{(d)}_P=p_P-\alpha_d\left(1+\sum_{1\le i<d}T_df_i(P)\right)
\]
proves the bound inductively since
\((\alpha_d/\alpha_i)\delta^i=O_d(n^{i-d}\delta^i)=O_d(\delta^d)\).

\begin{prop}\label{above}
Under the hypotheses of Theorem~\ref{mixing}, uniformly in \(v\),
\[
 \mathcal R_v:=\sum_{j\ge2}\norm{L_v f_j}^2
 \ll_Q(\Lambda-1)(\Lambda\delta^2+\Lambda^5/n).
\]
\end{prop}
\begin{proof}
By orthogonality of the images of the levels and \(p_S=\alpha_d T_df(S)\)
for \(|S|=d\),
\[
 \E_\rho Y_d=H_d,\qquad
 H_d=\alpha_d\binom nd\norm{T_d f_d}^2
 \gg_d\frac{\norm{f_d}^2}{\binom nd}.
\]
We used \eqref{level} with \(m=d\) and \(\alpha_d\binom nd\asymp_d1\).
With the smallest even \(p\ge\max(2,\Lambda)\), interpolation and
Lemma~\ref{moment} give
\[
 H_d\le\norm f^{2/p}\|Y_d\|_{L^p(U)}
 \ll_d\Lambda^d\max\{\delta^d,\sqrt{H_d/n}\}.
\]
Thus by \eqref{low}, also when \(H_d=0\),
\[
 \norm{L_v f_d}^2\ll_{Q,d}H_d
 \ll_d\Lambda^d\delta^d+\Lambda^{2d}/n,\qquad d=2,3.
\]
For \(j\ge4\), \eqref{fixedstart} with \(s=4\) gives \(O_Q(m^{-4})\)
up to the \(o(n^{-2})\) tail, where \(m=\lfloor n^{a'/2}/\sqrt\Lambda\rfloor\).
Since \(\Lambda\delta=o(1)\), this yields
\[
 0\le \mathcal R_v\ll_Q\Lambda^2\delta^2+\Lambda^6/n.
\]
For \(\Lambda\ge2\) use \(\Lambda\le2(\Lambda-1)\).
For \(1\le\Lambda\le2\) the bounds \eqref{low} for \(2\le j\le k\)
and \eqref{high} above \(k\), together with \eqref{domination} and the
support cutoff, give directly
\(\mathcal R_v\ll_Q\norm{f-1}^2/n^2\ll_Q(\Lambda-1)/n^2\).
\end{proof}

\section{Entropy and the first level}\label{entropy}
Here \(p_e=\PP_\rho(e\in M)\). Define
\[
 w_e=p_e-1/D_n,\quad S_2=\sum_e w_e^2,\quad
 \mathcal D=(\ln 2)D(\rho\Vert U)\le(\Lambda-1)\ln2,\quad
 N=D_n\delta,\quad L=\ln N .
\]
Thus \(\mathcal D\) is the relative entropy in nats. To measure how
the squared deviations are distributed below the cap, define
\[
 P_2=\sum_e w_e^2(1-w_e/\delta)\ge0 .
\]
For permutations, a related comparison due to Bristiel and Caputo
\cite[Theorem~1.17 and Lemma~4.1]{BC} bounds the sum of the relative
entropies of the individual images by \(n\ln n\,\mathcal D/\ln(n!)\).
Our estimate compares a weighted quadratic quantity directly to
\(\mathcal D\) under a cap on each edge probability.

\begin{thm}\label{ent}
Suppose only that \(p_e\le\delta=n^{-a'}\) for every edge, with
\(0<a'<1\) fixed, and \(\mathcal D=O((\log n)^{A_*})\) for some fixed \(A_*\).
Then in either geometry
\begin{equation}\label{best1}
 (L-1)S_2+(L-2)P_2
 \le\delta\mathcal D\left(1+O\!\left(\frac{L^2}{N}\right)\right).
\end{equation}
\end{thm}
\begin{proof}
We may assume \(\mathcal D>0\) and \(n\) large. For any test statistic
\(Z\) we use the variational bound
\[
 \E_\rho Z\le\mathcal D+\ln\E_U e^Z,
\]
which follows by comparing \(\rho\) to the law with density proportional
to \(e^Z\) relative to \(U\).

\bpar{Large deviations.}
Set \(\tau=4L/D_n,\ A=\{e:|w_e|\ge\tau\}\).
Let \(S_A,P_A\) denote its contributions to \(S_2,P_2\).
On \(A\) we have \(w_e>0\), since \(w_e\ge-1/D_n\). Put
\(x_e=w_e/\delta\) there and choose
\[
 g(x)=x+(1-2/L)x(1-x),\qquad
 Z=L\sum_{e\in M\cap A}g(x_e),\qquad y_e=e^{Lg(x_e)}-1.
\]
For \(4L/N\le x\le1\) we have \(e^{Lg(x)}-1\le Nx^2\).
On \([4L/N,1/3]\) use \(g(x)\le2x\). The derivative of
\((e^z-1)/z^2\) has sign given by \((z-2)e^z+2\), which starts at zero,
decreases until one and then increases. The maximum of the ratio on any
compact positive interval is at an endpoint. At \(4L/N\) use
\(e^{8L^2/N}-1\le16L^2/N\) for large \(N\), and at \(1/3\) use
\(N^{2/3}\le N/9\). For \(1/3\le x\le1\), writing \(z=1-x\), we have
\[
 -2\ln x\le2z+\frac{z^2}{1-z}\le2z+3z^2
 \le 2z+(L-2)z^2=L(1-g(x))
\]
by the logarithm series for \(L\ge5\). Thus \(Lg(x)\le L+2\ln x\).
It follows that
\[
 \mu_A:=D_n^{-1}\sum_{e\in A}y_e\le S_A/\delta,\qquad
 \E_\rho Z=L\sum_{e\in A}p_e g(x_e)
 \ge \frac{LS_A+(L-2)P_A}{\delta}.
\]

Expand \(\prod_{e\in A}(1+y_e\ind_{\{e\in M\}})\).
All terms are nonnegative and only disjoint sets contribute. Hence
\[
 \E_U e^Z\le\sum_{i=0}^n \alpha_i D_n^i\,\frac{\mu_A^i}{i!},
 \qquad \alpha_i D_n^i\le(2e)^i .
\]
The coarse estimate follows from \(\alpha_i\le(e/n)^i\).
The variational bound gives \((L-2e)S_A/\delta\le\mathcal D\),
so \(\mu_A\) is at most polylogarithmic. To recover the constant, put
\(b=\lceil16e^2(\mu_A+\ln n)\rceil=o(n)\).
For \(i\le b\),
\[
 \alpha_i D_n^i=\prod_{j=0}^{i-1}(1-cj/D_n)^{-1}
 \le (1+O(b/n))^i .
\]
For \(i>b\), if \(\mu_A>0\),
\[
 \frac{(2e\mu_A)^i}{i!}
 \le 2e\mu_A\left(\frac{2e^2\mu_A}{i-1}\right)^{i-1}
 \le 2e\mu_A\,8^{-(i-1)} .
\]
The tail vanishes for \(\mu_A=0\). Summing gives
\(\ln\E_U e^Z\le(1+O(b/n))\mu_A\), with error proportional to \(\mu_A\)
even near zero. As \(b\) is polylogarithmic and \(a'>0\),
\(b/n=o(1/N)\). We conclude
\[
 (L-1)S_A+(L-2)P_A
 \le\delta\mathcal D+O(S_A/N)
 \le\delta\mathcal D(1+O(1/(NL))) .
\]

\bpar{Small deviations.}
Subtract the arithmetic mean of \(z_e=w_e\ind_{\{e\notin A\}}\)
over all \(nD_n\) edges to form \(a_e\). Put
\(S_*=\sum_{e\notin A}w_e^2\) and \(F(M)=\sum_{e\in M}a_e\).
Then \(\sum_e a_e=0,\ \max |a_e|\le2\tau,\ \sum_e a_e^2\le S_*\),
\(\E_U F=0\), and since \(\sum_e w_e=0\),
\[
 \E_\rho F=\sum_e w_e a_e=S_* ,
\]
No vertexwise centring is required.

We use an exchangeable pair \cite{Ch,OT}. From \(M\sim U\) choose two
edges uniformly and replace them uniformly by one of the \(c\) other
legal pairings of their four vertices. The transition is symmetric.
For \(F'=F(M')\) and \(\lambda=2/n+1/(c\binom n2)\) we have
\(\E[F-F'\mid M]=\lambda F\). Each present edge is removed with
probability \(2/n\), and each absent edge is inserted by exactly one of
the \(c\binom n2\) moves.

Let \(\psi(t)=\ln\E_U e^{tF}\) for \(t\ge0\), and let \(\E_t\)
denote expectation when \(M\) has density \(e^{tF-\psi(t)}\) while the
conditional move is unchanged. Then \(\PP_t(e\in M)\le e^{8t\tau}/D_n\).
Indeed, at a fixed endpoint transposing two candidate partners bijects
the two fibres and changes \(F\) by at most \(8\tau\).
Applying Cauchy--Schwarz to the four weights in a move gives
\[
 \E_t(F-F')^2\le4\left(\frac2n\frac{e^{8t\tau}}{D_n}
                     +\frac1{c\binom n2}\right)S_* .
\]
Use exchangeability under \(U\) before tilting. Bounding the average
of the exponential along the line segment from \(tF\) to \(tF'\) by
the mean of its endpoint values gives
\[
 \psi'(t)
 =\frac{\E[(F-F')(e^{tF}-e^{tF'})]}{2\lambda\,\E_U e^{tF}}
 \le\frac{t}{2\lambda}\E_t(F-F')^2
 \le 6\frac{t}{n}e^{8t\tau}S_* .
\]
For the last inequality use \(D_n\ge n\) and
\((c\binom n2\lambda)^{-1}=1/D_n\).
Integration and the variational bound yield
\(tS_*\le\mathcal D+3t^2e^{8t\tau}S_*/n\).
Taking \(t=1/(8\tau)\), we have \(3et/n=o(1)\), whence
\(S_*\le16\tau\mathcal D=64\delta L\mathcal D/N\).
As \(0\le P_2-P_A\le(1+1/N)S_*\), the small deviations cost at most
\(O(\delta\mathcal D L^2/N)\) in \eqref{best1}. This proves the theorem.
\end{proof}

\subsection{The observable first level}
\begin{proof}[Proof of the upper bound in Theorem~\ref{mixing}]
For \(n\ge2\) we have \(\norm{T_1(f-1)}^2=D_n S_2/n\).
Equality at \(m=1\) in Lemma~\ref{levels} gives
\(\norm{f_1}^2=D_n S_2/b_1(n)\).
The restriction of \(K_v\) to \(W_1\) is scalar with value
\[
 \lambda_v=\frac{D_n h_v/n-1}{D_n-1}.
\]
Indeed, conditionally on \(M\), the posterior matching contains a given
present edge with probability \(\sum_{i:v_i>0}(v_i/n)/v_i=h_v/n\),
since its signs are compatible. By symmetry under the stabiliser of \(M\)
and a fixed endpoint, every other partner has probability
\((1-h_v/n)/(D_n-1)\). The difference is the eigenvalue on the
centred edge indicators spanning \(W_1\).

By orthogonality and Proposition~\ref{above}, uniformly in \(v\),
\begin{equation}\label{leading}
 \begin{aligned}
 \norm{L_v(f-1)}^2
   &=\frac{\lambda_v D_n}{b_1(n)}S_2+\mathcal R_v,\\
 0\le \mathcal R_v&\ll_Q
  (\Lambda-1)\left(\Lambda n^{-2a'}+\Lambda^5/n\right).
 \end{aligned}
\end{equation}
The coefficient is \(ch_v-1+O_Q(1/n)\).
This is an additive estimate, including when \(S_2=0\).
For \(c=h_v=1\) the observation is deterministic. If \(c=2,\ h_v=1\),
the signs still carry information. If \(\Lambda=1\) then \(f=1\).
Otherwise, when \(ch_v>1\), applying \eqref{best1} gives
\[
 \norm{L_v(f-1)}^2\le
 \frac{(ch_v-1)(\Lambda-1)\delta\ln2}{L-1}
 \left[1+O_Q\!\left(
 \frac{L^2}{N}+\Lambda\delta L+\frac{\Lambda^5 L}{N}
 \right)\right].
\]
All three error terms are \(o(1/L)\) by \eqref{prereq}.
Finally \(L=(1-a')\ln n+\ln c+O(1/n)\).
\end{proof}

\begin{cor}\label{stability}
Assume \eqref{prereq}, \(ch_v>1\), \(\Lambda>1\), and
\[
 \frac{(L-1)\norm{L_v(f-1)}^2}{(ch_v-1)(\Lambda-1)\delta\ln2}\to1 .
\]
Then \(\mathcal D/((\Lambda-1)\ln2)\to1\), \(P_2/S_2\to0\), and
for every fixed \(\eta>0\),
\[
 \sum_{p_e\le(1-\eta)\delta} w_e^2
 \le P_2/\eta=o(S_2).
\]
If the initial ratio is \(1+o(1/L)\), then \(P_2/S_2=o(1/L)\).
\end{cor}
\begin{proof}
By \eqref{leading} the ratio \((L-1)S_2/((\Lambda-1)\delta\ln2)\)
has the same limit and differs from the initial ratio by \(o(1/L)\).
In particular \(S_2>0\) eventually. Compare \eqref{best1} with
\(\mathcal D\le(\Lambda-1)\ln2\). The stated sum is bounded by
\(P_2/\eta\) term by term.
\end{proof}

\section{Extremal examples}\label{ext}
\begin{prop}\label{speed}
In both geometries, for every positive integer sequence \(h=h(n)\) of
at most polylogarithmic growth there are uniform laws on subfamilies
satisfying \eqref{prereq} with \(\Lambda\sim(1-a')h\log n\) and,
uniformly in the colour type,
\[
 \norm{L_v(f-1)}^2=(ch_v-1+o(1))h\delta .
\]
They can be chosen so that, with \(\kappa_h=\ln h-(\ln h!)/h\),
\[
 \frac{\delta\mathcal D}{S_2}=L-\kappa_h+o(1),\qquad
 \frac{(ch_v-1)\delta(\Lambda-1)\ln2}{\norm{L_v(f-1)}^2}
 =L-\kappa_h+o(1)\quad(ch_v>1).
\]
In particular \(\kappa_h\to1\) if \(h\to\infty\).
\end{prop}
\begin{proof}
\bpar{Restricted partners.}
Choose \(h\) distinct vertices, on the left if \(c=1\). Give each its
own set of \(s=\lceil1/\delta\rceil\) legal partners, all sets disjoint
and avoiding the chosen vertices. This is possible since \(hs=o(n)\).
Choose the partners uniformly and independently, then complete uniformly.
All members have equal probability and
\[
 \mathcal D=(\Lambda-1)\ln2
 =\ln\frac{F_c(n)}{s^h F_c(n-h)}=h(L+o(1)).
\]
For a compatible prescription specifying \(i\) of these partners and
\(l\) other edges, the probability is at most
\(s^{-i}F_c(n-h-l)/F_c(n-h)\) for \(l\le n-h\), and zero otherwise.
For \(m=n-h\), \((m)_l\ge(m/e)^l\), so this is at most \(\delta^{i+l}\)
for large \(n\). The \(hs\) designated edges have marginal \(1/s\).
Thus \(S_2\ge hs(1/s-1/D_n)^2=(1-o(1))h\delta\).
Together with \eqref{best1} and \eqref{leading} this proves the first
claim. For \(h=1\) we have exactly \(f\in V_1\) and
\(\norm{L_v(f-1)}^2=\lambda_v(D_n/s-1)\).
This already gives the leading coefficient.

\bpar{Exactly prescribed number of hits.}
Mark a partial matching \(R\) of \(r=\lceil h/\delta\rceil=o(n)\) edges
and take the uniform law on \(\{|M\cap R|=h\}\).
By symmetry the selected \(h\) edges form a uniform subset of \(R\).
With \(m=n-h\), the probability \(P_0\) that a free completion avoids the
other \(r-h\) marked edges satisfies
\[
 1-(r-h)/D_m\le P_0\le1.
\]
This ensures existence for large \(n\). For a prescription of \(i\)
marked and \(l\) unmarked edges we may assume \(i\le h,\ l\le m\),
since otherwise the probability is zero. When \(l=0\) the probability
is \((h)_i/(r)_i\le(h/r)^i\le\delta^i\). For \(l\ge1\) conditioning on
the selected edges bounds it by
\[
 \frac{(h)_i}{(r)_i}\frac{F_c(m-l)}{F_c(m)P_0}
 \le\delta^i\,2(e/m)^l\le\delta^{i+l}.
\]
Any conflict has zero contribution. The factor two is absorbed only
for \(l\ge1\).

The number of members is \(\binom rh F_c(m)P_0\). Thus
\begin{align*}
 \frac{\mathcal D}h
 &=\frac{(\Lambda-1)\ln2}h
 =\frac1h\ln\frac{F_c(n)}{\binom rh F_c(m)P_0}\\
 &=L-\kappa_h+O\big(\delta+h/n+1/N\big).
\end{align*}
Indeed \(\ln(F_c(n)/F_c(m))=h\ln D_n+O(h^2/n)\),
\(\ln\binom rh=h\ln r-\ln h!+O(h^2/r)\),
\(\ln r=\ln(h/\delta)+O(\delta/h)\) and \(-\ln P_0=O(r/n)\).
Stirling gives \(\kappa_h=1-\ln(2\pi h)/(2h)+O(1/h^2)\) as \(h\to\infty\).

We evaluate \(S_2\) directly. Marked edges have marginal \(h/r\).
For an unmarked edge, condition on the selection. If available, its
probability is at most \(1/(D_m-2)\) in the conditioned completion.
To see this, from a completion containing \(xy\), fix \(x\) and choose
one of its \(D_m\) possible partners, including \(y\) for the identity.
For \(z\ne y\) pair \(x\) with \(z\) and \(y\) with the old partner
of \(z\). Each new pair rules out at most one choice because the
forbidden edges are disjoint. The output recovers \(z\) as the new
partner of \(x\), then the original completion by reversing the switch.
Counting these distinct outputs proves the bound.

After averaging, \(w_e\le O(h/n^2)\) off \(R\). Thus the sum of the
positive parts there is \(O(h)\). The signed sum is \(-h+r/D_n=O(h)\)
and each \(|w_e|=O(1/n)\), so
\[
 S_2=r(h/r-1/D_n)^2+O(h/n)
     =h\delta\left(1+O(\delta/h+1/N)\right).
\]
This proves the first ratio since \(L(\delta/h+1/N)=o(1)\).
For the second, \eqref{leading} and \(\Lambda=O(h\ln n)\) give
\(\norm{L_v(f-1)}^2=(ch_v-1)S_2(1+o(1/L))\) for \(ch_v>1\).
This relative precision is needed to invert a ratio of order \(L\).
For \(ch_v=1\) the observation is deterministic.
\end{proof}

Taking all \(Q\) colours present and \(h=1\) gives the best leading
coefficient in Theorem~\ref{mixing}. Taking \(h=\lceil\ln n\rceil\)
excludes any fixed positive increase of \(L-1\) at the stated precision.
This completes the proof of that theorem. The examples concern the
full class in \eqref{prereq}. There is no assertion of sharpness for
each prescribed \(\Lambda\) or of realisability as leaves in Section~\ref{sel}.

\subsection{Sharpness of the stability penalty}
With \(L-1\) fixed, the coefficient \(L-2\) in \eqref{best1} cannot be
increased by a positive constant at the stated error scale. To see this,
in the second construction take
\[
 h=\lceil L^4\rceil,\quad z=L^{-2},\quad
 \theta=1-z,\qquad r=\lceil h/(\theta\delta)\rceil .
\]
The same inclusion bounds hold since \(h/r\le\delta\) and \(r=o(n)\).
The estimates above, uniform for \(1/2\le\theta\le1\), give
\[
 \frac{\mathcal D}h=L+\ln\theta-\kappa_h+
 O(\delta+h/n+1/N),\qquad
 \frac{S_2}{h\delta}=\theta+O(\delta/h+1/N).
\]
Also \(P_2/(h\delta)=\theta(1-\theta)+O(\delta/h+1/N)\).
On marked edges \(w_e/\delta=\theta+O(\delta/h+1/N)\), and all other
edges together contribute \(O(h/n)\) to \(P_2\).
Since \(1-\kappa_h=O(\ln h/h)=o(z)\),
\[
 \frac{\delta\mathcal D-(L-1)S_2}{P_2}
 =\frac{(L-1)z+\ln(1-z)+o(z)}{(1-z)z+O(\delta/h+1/N)}
 = L-2+o(1).
\]
Here \(Lz\to0\) and \(L(\delta/h+1/N)=o(z)\).
The error on the right of \eqref{best1} divided by \(P_2\) is
\(O(L^5/N)=o(1)\), proving the claim.

\subsection{The power in the quadratic moment bound}
No \(p^{2-\varepsilon}\) with fixed \(\varepsilon>0\) can replace
\(p^2\) in \eqref{quad} uniformly. For large even \(p\) take \(n=p^2\)
and \(r=\lfloor p/\ln p\rfloor\). Give alternating signs to the edges
of \(r\) vertex-disjoint copies of \(K_{2,2}\).
The coefficient of a pair of edges is the product of their signs
when they come from distinct copies, and zero otherwise.
The two incident signs cancel at each vertex, giving harmonicity.
Then \(B_2^\infty=1,\ H_2=16\binom r2\).
Forcing the two positive edges in every square has probability
\(\alpha_{2r}\ge(cn)^{-2r}\) and gives \(Y=4\binom r2\). Thus
\(\|Y\|_p\gg(p/\ln p)^2\) while the maximum in \eqref{quad} stays
bounded. A logarithmic improvement remains possible.

These coefficients can also occur up to scaling in the definition
using \(f_2\). Indeed for any harmonic quadratic tensor its sum \(Y\)
belongs to \(W_2\). Conditional on one edge, terms containing it sum
to zero by harmonicity. For the disjoint terms the cancellation in
\eqref{harm} would place all four slots on the two excluded endpoints,
which is impossible. The map from coefficients to \(Y\) is injective by
the full-sample second moment in Lemma~\ref{levels}, whose derivation uses
only harmonicity and \(R_n\succeq I\). Conversely \(T_2\) injects \(W_2\)
into the harmonic space, hence is onto by dimension. Adding to one a
sufficiently small multiple of the centred preimage gives a density
between \(1/2\) and \(3/2\). It satisfies \eqref{prereq} since
\((3/2)(e/n)^j\le\delta^j\) for every \(j\ge1\) and large \(n\).
The estimate is homogeneous.

\section{Near maximisers at a prescribed budget}\label{endresult}
The transport theorem uses the actual information in the mean case.
We finish by expressing its conclusions in terms of the two quantities
that may be available instead, the assigned budget and the family size.

\begin{cor}\label{cor:budget}
Fix the law in Theorem~\ref{main} and either constraint at \(JX\).
Let \(h=L(X)-\log N=o(X)\) and \(x_0=g_\F/J\). Then
\begin{equation}\label{slack}
 0\le X-x_0\le\frac{h}{\log(cX)}+O_{\rm law}\!\left(1+\frac{h^2}{X(\log X)^3}\right).
\end{equation}
The coefficient of \(h/\log(cX)\) is optimal for both constraints.
All upper bounds in Theorem~\ref{th:stab} hold with \(X\) in place of
\(x\), \(h\) in place of \(\Delta\), and \(\varrho_X=h/X+\omega\)
with \(\omega\) chosen at \(X\). This includes normalising distances
by \(X\). The radius conclusions and \eqref{slack} also hold for the
two list problems, measuring \(h\) from their own log maxima and
taking \(X=b\) for transversals.
\end{cor}
\begin{proof}
Write \(B(u)=\ph(u)+d(\log u)^2/(2J)\).
The mean bound at \(x_0\) and the count at \(X\) first imply
\(x_0\sim X\), since for each fixed \(0<\epsilon<1\) the loss at
\((1-\epsilon)X\) has order \(X\log X\).
Thus \(B(X)-B(x_0)\le h+O_{\rm law}(\log X)\). The derivative first
gives \(X-x_0=O(1+h/\log X)\). Since \(B''(u)=O(1/X)\) on this
interval, we can also use the sharper integral lower bound
\[
 B(X)-B(x_0)\ge (X-x_0)\log(cX)-O((X-x_0)^2/X).
\]
Substitution of the first estimate gives \eqref{slack}.
For sharpness take all matchings at admissible sizes \(n\), with
\(X=G_n/J+\sqrt n\). The common mixture gives divergence \(G_n\) for
every member by transitivity. Section~\ref{count} gives
\(\log F_c(n)=B(G_n/J)+O_{\rm law}(\log n)\), hence
\(h\sim\sqrt n\log(cX)\).

Now \(X-x_0=o(X/\log X)\), so the window is unchanged. For \(x=X\)
in the radius case or \(x=x_0\) in the mean case,
\(\Delta\le h+O_{\rm law}(\log X)\) and
\(\varrho\le(1+o(1))\varrho_X\). The same \(\omega\) is admissible
at \(x\le X\). Apply Theorem~\ref{th:stab}, rescale by \(x/X\) and,
for the exact threshold in \eqref{eq:trade}, truncate the rescaled
quadratic bound at \(A\varrho_X^{1/3}\). Both list maxima have log
size \(B(X)+O(\log X)\) and both supply a radius centre.
\end{proof}

For instance, a family within a fixed factor of the maximum leaves
only \(O_{\rm law}(1)\) units of information unused. This precision
does not determine the coefficient of \(\log b\) in the transversal
problem. Changing the budget by one unit already changes the main
term by order \(\log b\). A further term would require finer control
of this loss or a comparison that avoids it.

\clearpage
\appendix
\section{Optimal sampling coefficients}\label{app}
The elementary Lemma~\ref{levels} suffices for all results above.
Here we extract the exact constants from the spectral theory of inclusion
matrices and Jack polynomials \cite{FL,AF,Li,SR}.

\begin{prop}\label{opt}
For \(1\le j\le m<n\) put
\[
 \omega_{n,m,j}=
 \frac{\binom mj}{\binom nj}
 \left(1+\frac{j(n-m)}{(n-j)D_{n-m}}\right).
\]
Set \(\omega_{n,n,j}=1\). For any real \(f\),
\begin{equation}\label{best}
 \sum_{j=1}^m\omega_{n,m,j}\norm{f_j}^2
 \le\norm{T_m(f-\E_U f)}^2.
\end{equation}
Each coefficient on a nonzero level is best possible. For \(m<n\) the
minimum on level \(j\) is attained at the hook \((n-j,1^j)\).
If \(n-m\ge2\) it is the unique minimising partition on that level.
\end{prop}
\begin{proof}
Put \(k=n-m\ge1\). The ordinary matrix of \(T_m^*T_m\), acting by
summation, is
\[
 \frac{H_m}{\binom nm F_c(k)},\qquad
 H_m(M,M')=\binom{|M\cap M'|}{m}.
\]
The denominator is the row sum. These are inclusion matrices times their
transposes as in \cite[\S3]{FL}. The simultaneous decomposition is indexed
by \(\lambda\vdash n\), with representation shape \(2\lambda\) on \(2n\)
letters in the complete graph case. Put \(d=\lambda_1\) and
\(h_i=\lambda_i'-1\), the number of cells below the first row in column \(i\).

\bpar{Normalisation.}
The eigenvalue of \(H_m\) on the component indexed by \(\lambda\) is
\begin{equation}\label{spec}
 \sum_{\substack{B\subset\{1,\ldots,d\}\\|B|=k}}
 \prod_{i=1}^{k}(D_{k-i+1}+h_{b_i}),\qquad
 B=\{b_1<\cdots<b_k\}.
\end{equation}
To derive this, write the integral form of the Jack polynomial as
\(J_\lambda^{(c)}=\sum_\mu\theta_\mu^\lambda(c)p_\mu\) in power sums.
The coefficients are the eigenvalues of the cycle relations in the two
geometries \cite[proof of Corollary~4.3]{FL}. Each part of size one
corresponds to a common edge. Thus, writing \(m_1(\mu)\) for their number,
the required eigenvalue is
\[
 \sum_\mu\theta_\mu^\lambda(c)\binom{m_1(\mu)}m
 =[z^m]J_\lambda^{(c)}(p_1=1+z,\ p_i=1\ \text{for }i\ge2),
\]
In particular an ordinary derivative would have to be divided by \(m!\).
Equivalently,
\[
 [x_0^k x_1\cdots x_m]p_\mu=m!\binom{m_1(\mu)}m .
\]
Each of the variables of exponent one must be assigned a distinct
\(p_1\) factor, and all remaining factors go to \(x_0\).
By linearity the eigenvalue equals
\([x_0^k x_1\cdots x_m]J_\lambda^{(c)}/m!\), which is precisely
\(K^{(c)}_{(k)}(\lambda)\) of \cite[eq.~(7)]{AF}.
By \cite[Theorem~5.12]{AF} it equals
\[
 \sum_{\substack{A\subset\lambda,\ |A|=k\\
                 \text{distinct columns}}}
        \prod_{R\text{ row of }\lambda}F_c(|R\cap A|).
\]
For fixed columns \(B\), select cells from right to left. At column
\(b_i\) each available row \(R\) multiplies the weight by \(1+c\,a_R\)
where \(a_R\) cells have already been chosen in that row. All previously
chosen rows remain available as heights increase to the left.
Summing gives \(1+h_{b_i}+c(k-i)\), independently of earlier choices.
This proves \eqref{spec}, in agreement with the column grouping in
\cite[proof of Theorem~7]{Li}. For \(\lambda=(n)\) the row sum is
\(\binom nk F_c(k)\).

\bpar{Minimisation.}
The formula is positive exactly when \(d\ge k\). Since
\(\operatorname{im}H_m=V_m\), applying this fact at each \(m\) (and using
the constants at \(m=0\)) identifies \(W_j\) with \(d=n-j\).
In particular \(W_n=0\) for \(n\ge1\).
Dividing by \(\binom nk F_c(k)\) and taking \(B\) uniform among the
\(k\)-subsets of the \(d\) columns gives the normalised eigenvalue
\[
 \frac{\binom dk}{\binom nk}
 \E_B\prod_{i=1}^k\left(1+\frac{h_{b_i}}{D_{k-i+1}}\right)
 \ge
 \frac{\binom mj}{\binom nj}
 \left(1+\frac{k j}{dD_k}\right).
\]
Indeed all terms are nonnegative, \(D_{k-i+1}\le D_k\) and
\(\E_B\sum_i h_{b_i}=kj/d\).
For a hook only \(h_1=j\) is positive and whenever selected it comes
first. Hence equality holds. If \(k\ge2\) and two heights are positive,
both are selected with positive probability, making the product bound
strict. For \(k=1\) all eigenvalues are one by unique completion. The
case \(m=n\) is immediate. Orthogonality proves the assertion, with
optimality witnessed by a function on the minimising component.
For densities one can add a small multiple of that function to one.
\end{proof}
This refines \eqref{level} since for \(d=n-j,\ k=n-m>0\),
\[
 \frac{b_j(n)}{b_j(m)}=1+\frac{jk}{dD_d+j(m-j)}
 \le 1+\frac{jk}{dD_k}.
\]
Sharpness for the observation experiment is addressed separately in
Proposition~\ref{speed}.

\subsection*{Example at size four}
Take \(n=4\) and reveal \(m=2\) edges. The partitions of a given level
can already have different eigenvalues. The following table compares
the elementary lower bound in \eqref{level} with the eigenvalue obtained
from \eqref{spec} after normalisation.
\begin{center}
\begin{tabular}{@{}ccrrrr@{}}
\toprule
&&\multicolumn{2}{c}{Bipartite}&\multicolumn{2}{c}{Complete graph}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
\(j\)&\(\lambda\)&Bound&Eigenvalue&Bound&Eigenvalue\\
\midrule
\(1\)&\((3,1)\)&\(3/5\)&\(2/3\)&\(9/16\)&\(11/18\)\\
\(2\)&\((2,1,1)\)&\(1/3\)&\(1/3\)&\(5/18\)&\(5/18\)\\
\(2\)&\((2,2)\)&\(1/3\)&\(1/2\)&\(5/18\)&\(4/9\)\\
\bottomrule
\end{tabular}
\end{center}
For example, on level two both columns must be selected. The hook has
heights below the first row \((2,0)\), whereas \((2,2)\) has heights
\((1,1)\). Their unnormalised eigenvalues are \(D_2+2\) and
\(2(D_2+1)\), respectively, with common row sum \(6D_2\).

\end{document}